\documentclass[11pt,reqno]{amsart}

\usepackage[margin=0.90in,footskip=24pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs,array,multirow,tabularx,longtable}
\usepackage{graphicx}
\usepackage[table]{xcolor}
\usepackage{enumitem}
\usepackage{verbatim,fancyvrb}
\usepackage{microtype}
\AddToHook{env/verbatim/begin}{\microtypesetup{protrusion=false}}
\AddToHook{env/Verbatim/begin}{\microtypesetup{protrusion=false}}
\usepackage{placeins}
\usepackage{flafter}
\usepackage{float}
\newfloat{paperbox}{htbp}{lob}
\usepackage{needspace}
\usepackage{etoolbox}
\usepackage{newunicodechar}
\newunicodechar{₀}{\ifmmode_0\else\textsubscript{0}\fi}
\newunicodechar{₁}{\ifmmode_1\else\textsubscript{1}\fi}
\newunicodechar{₂}{\ifmmode_2\else\textsubscript{2}\fi}
\newunicodechar{₃}{\ifmmode_3\else\textsubscript{3}\fi}
\newunicodechar{₄}{\ifmmode_4\else\textsubscript{4}\fi}
\newunicodechar{₅}{\ifmmode_5\else\textsubscript{5}\fi}
\newunicodechar{₆}{\ifmmode_6\else\textsubscript{6}\fi}
\newunicodechar{₇}{\ifmmode_7\else\textsubscript{7}\fi}
\newunicodechar{₈}{\ifmmode_8\else\textsubscript{8}\fi}
\newunicodechar{₉}{\ifmmode_9\else\textsubscript{9}\fi}
\newunicodechar{⁰}{\ifmmode^0\else\textsuperscript{0}\fi}
\newunicodechar{⁴}{\ifmmode^4\else\textsuperscript{4}\fi}
\newunicodechar{⁵}{\ifmmode^5\else\textsuperscript{5}\fi}
\newunicodechar{⁶}{\ifmmode^6\else\textsuperscript{6}\fi}
\newunicodechar{⁷}{\ifmmode^7\else\textsuperscript{7}\fi}
\newunicodechar{⁸}{\ifmmode^8\else\textsuperscript{8}\fi}
\newunicodechar{⁹}{\ifmmode^9\else\textsuperscript{9}\fi}
\newunicodechar{ᵃ}{\ifmmode^a\else\textsuperscript{a}\fi}
\newunicodechar{ᵇ}{\ifmmode^b\else\textsuperscript{b}\fi}
\newunicodechar{ᶜ}{\ifmmode^c\else\textsuperscript{c}\fi}
\newunicodechar{ᵈ}{\ifmmode^d\else\textsuperscript{d}\fi}
\newunicodechar{ᵉ}{\ifmmode^e\else\textsuperscript{e}\fi}
\newunicodechar{ᶠ}{\ifmmode^f\else\textsuperscript{f}\fi}
\newunicodechar{ᵍ}{\ifmmode^g\else\textsuperscript{g}\fi}
\newunicodechar{ʰ}{\ifmmode^h\else\textsuperscript{h}\fi}
\newunicodechar{ⁱ}{\ifmmode^i\else\textsuperscript{i}\fi}
\newunicodechar{ʲ}{\ifmmode^j\else\textsuperscript{j}\fi}
\newunicodechar{ᵏ}{\ifmmode^k\else\textsuperscript{k}\fi}
\newunicodechar{ˡ}{\ifmmode^l\else\textsuperscript{l}\fi}
\newunicodechar{ᵐ}{\ifmmode^m\else\textsuperscript{m}\fi}
\newunicodechar{ⁿ}{\ifmmode^n\else\textsuperscript{n}\fi}
\newunicodechar{ᵒ}{\ifmmode^o\else\textsuperscript{o}\fi}
\newunicodechar{ᵖ}{\ifmmode^p\else\textsuperscript{p}\fi}
\newunicodechar{ʳ}{\ifmmode^r\else\textsuperscript{r}\fi}
\newunicodechar{ˢ}{\ifmmode^s\else\textsuperscript{s}\fi}
\newunicodechar{ᵗ}{\ifmmode^t\else\textsuperscript{t}\fi}
\newunicodechar{ᵘ}{\ifmmode^u\else\textsuperscript{u}\fi}
\newunicodechar{ᵛ}{\ifmmode^v\else\textsuperscript{v}\fi}
\newunicodechar{ʷ}{\ifmmode^w\else\textsuperscript{w}\fi}
\newunicodechar{ˣ}{\ifmmode^x\else\textsuperscript{x}\fi}
\newunicodechar{ʸ}{\ifmmode^y\else\textsuperscript{y}\fi}
\newunicodechar{ᶻ}{\ifmmode^z\else\textsuperscript{z}\fi}
\newunicodechar{ᵀ}{\ifmmode^T\else\textsuperscript{T}\fi}
\newunicodechar{⁺}{\ifmmode^+\else\textsuperscript{+}\fi}
\newunicodechar{⁻}{\ifmmode^-\else\textsuperscript{-}\fi}
\newunicodechar{ᐟ}{\ifmmode\text{\textsuperscript{/}}\else\textsuperscript{/}\fi}
\newunicodechar{⁄}{/}
\newunicodechar{∕}{/}
\newunicodechar{⊗}{\ifmmode\otimes\else$\otimes$\fi}
\newunicodechar{⊕}{\ifmmode\oplus\else$\oplus$\fi}
\newunicodechar{⊖}{\ifmmode\ominus\else$\ominus$\fi}
\newunicodechar{⊘}{\ifmmode\oslash\else$\oslash$\fi}
\newunicodechar{⊙}{\ifmmode\odot\else$\odot$\fi}
\newunicodechar{†}{\ifmmode\dagger\else\textdagger\fi}
\newunicodechar{ℏ}{\ifmmode\hbar\else$\hbar$\fi}
\newunicodechar{⟪}{\ifmmode\langle\!\langle\else$\langle\!\langle$\fi}
\newunicodechar{⟫}{\ifmmode\rangle\!\rangle\else$\rangle\!\rangle$\fi}
\newunicodechar{‖}{\ifmmode\Vert\else$\Vert$\fi}
\newunicodechar{′}{\ifmmode\text{$'$}\else$'$\fi}
\newunicodechar{″}{\ifmmode\text{$''$}\else$''$\fi}
\newunicodechar{‴}{\ifmmode\text{$'''$}\else$'''$\fi}
\newunicodechar{⪯}{\ifmmode\preceq\else$\preceq$\fi}
\newunicodechar{⪰}{\ifmmode\succeq\else$\succeq$\fi}
\newunicodechar{≼}{\ifmmode\preccurlyeq\else$\preccurlyeq$\fi}
\newunicodechar{≽}{\ifmmode\succcurlyeq\else$\succcurlyeq$\fi}
\newunicodechar{≺}{\ifmmode\prec\else$\prec$\fi}
\newunicodechar{≻}{\ifmmode\succ\else$\succ$\fi}
\newunicodechar{≾}{\ifmmode\precsim\else$\precsim$\fi}
\newunicodechar{≿}{\ifmmode\succsim\else$\succsim$\fi}
\newunicodechar{⊢}{\ifmmode\vdash\else$\vdash$\fi}
\newunicodechar{⊣}{\ifmmode\dashv\else$\dashv$\fi}
\newunicodechar{⊨}{\ifmmode\models\else$\models$\fi}
\newunicodechar{⊩}{\ifmmode\Vdash\else$\Vdash$\fi}
\newunicodechar{⊬}{\ifmmode\nvdash\else$\nvdash$\fi}
\newunicodechar{⊭}{\ifmmode\nvDash\else$\nvDash$\fi}
\newunicodechar{⟦}{\ifmmode[\![\else$[\![$\fi}
\newunicodechar{⟧}{\ifmmode]\!]\else$]\!]$\fi}
\newunicodechar{⊸}{\ifmmode\multimap\else$\multimap$\fi}
\newunicodechar{⇓}{\ifmmode\Downarrow\else$\Downarrow$\fi}
\newunicodechar{⇑}{\ifmmode\Uparrow\else$\Uparrow$\fi}
\newunicodechar{⟶}{\ifmmode\longrightarrow\else$\longrightarrow$\fi}
\newunicodechar{⟹}{\ifmmode\Longrightarrow\else$\Longrightarrow$\fi}
\newunicodechar{⟺}{\ifmmode\Longleftrightarrow\else$\Longleftrightarrow$\fi}
\newunicodechar{□}{\ifmmode\square\else$\square$\fi}
\newunicodechar{◇}{\ifmmode\lozenge\else$\lozenge$\fi}
\newunicodechar{⇌}{\ifmmode\rightleftharpoons\else$\rightleftharpoons$\fi}
\newunicodechar{⊻}{\ifmmode\veebar\else$\veebar$\fi}
\newunicodechar{ℋ}{\ifmmode\mathcal{H}\else$\mathcal{H}$\fi}
\newunicodechar{ℒ}{\ifmmode\mathcal{L}\else$\mathcal{L}$\fi}
\usepackage[
  colorlinks=true,
  linkcolor=navy,
  citecolor=navy,
  urlcolor=navy,
]{hyperref}
\hypersetup{
  pdftitle={Multi-Species Repulsive Lattice Gas Zero-Free Polydisks \& Ring Pinching},
  pdfauthor={Tyler B. Hughes},
  pdfsubject={MSC 2020: 82B20, 82B26, 05C31, 30C15, 68V20},
  pdfkeywords={repulsive lattice gas, Lee-Yang-Fisher zeros, Potts model, repulsive Blume-Emery-Griffiths model, zero-free polydisk, Lean 4}
}

\definecolor{navy}{HTML}{1B4F72}
\definecolor{rulegray}{HTML}{C6D2DC}
\definecolor{codebg}{HTML}{F7F9FB}
\providecolor{hcsNavy}{HTML}{1B4F72}
\providecolor{hcsLinkBlue}{HTML}{0055CC}
\providecolor{hcsDarkNavy}{HTML}{163A54}
\providecolor{hcsGold}{HTML}{D49B1A}
\providecolor{hcsAmberInk}{HTML}{8A5A00}
\providecolor{hcsAmberBg}{HTML}{FDF6E7}
\providecolor{hcsGreen}{HTML}{1E6B45}
\providecolor{hcsGreenBg}{HTML}{EAF5EF}
\providecolor{hcsRed}{HTML}{A62626}
\providecolor{hcsRedBg}{HTML}{FCEAEA}
\providecolor{hcsTint}{HTML}{EDF3F7}
\providecolor{hcsPanel}{HTML}{F2F4F6}
\providecolor{hcsRule}{HTML}{A6BCCB}
\providecolor{hcsMuted}{HTML}{4A5568}
\providecolor{hcsInk}{HTML}{1A1A1A}

\makeatletter
\renewcommand{\section}{\@startsection{section}{1}{\z@}%
  {2.2ex \@plus 0.6ex \@minus 0.2ex}%
  {1.1ex \@plus 0.2ex}%
  {\normalfont\large\bfseries}}
\renewcommand{\subsection}{\@startsection{subsection}{2}{\z@}%
  {1.6ex \@plus 0.4ex \@minus 0.2ex}%
  {0.7ex \@plus 0.2ex}%
  {\normalfont\normalsize\bfseries}}
\renewcommand{\paragraph}{\@startsection{paragraph}{4}{\z@}%
  {1.2ex \@plus 0.3ex \@minus 0.1ex}%
  {-0.6em}%
  {\normalfont\normalsize\bfseries}}
\mathchardef\paper@comma=\mathcode`\,
\mathcode`\,="8000
{\catcode`\,=\active \gdef,{\paper@comma\penalty200\relax}}
\AtBeginEnvironment{Verbatim}{\mathcode`\,=\paper@comma}
\AtBeginEnvironment{BVerbatim}{\mathcode`\,=\paper@comma}
\AtBeginEnvironment{LVerbatim}{\mathcode`\,=\paper@comma}
\AtBeginEnvironment{SaveVerbatim}{\mathcode`\,=\paper@comma}
\apptocmd{\FV@CatCodes}{\mathcode`\,=\paper@comma}{}{}
\AtBeginEnvironment{theorem}{\if@nobreak\else\needspace{5\baselineskip}\fi}
\AtBeginEnvironment{proposition}{\if@nobreak\else\needspace{5\baselineskip}\fi}
\AtBeginEnvironment{lemma}{\if@nobreak\else\needspace{5\baselineskip}\fi}
\AtBeginEnvironment{corollary}{\if@nobreak\else\needspace{5\baselineskip}\fi}
\AtBeginEnvironment{conjecture}{\if@nobreak\else\needspace{5\baselineskip}\fi}
\AtBeginEnvironment{mainresult}{\if@nobreak\else\needspace{5\baselineskip}\fi}
\def\LT@makecaption#1#2#3{%
  \LT@mcol\LT@cols c{\hbox to\z@{\hss\parbox[t]\LTcapwidth{%
    \centering\footnotesize\textsc{#1{#2.}}\enspace #3\endgraf\vskip\baselineskip}%
  \hss}}}
\makeatother

\newenvironment{highlightbox}[1][]{\par\medskip\noindent\ignorespaces}{\par\medskip}

\providecommand{\datesbox}[2]{}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{definition}

\theoremstyle{remark}

\theoremstyle{plain}

\providecommand{\square}{\mathbin{\mdlgwhtsquare}}

\makeatletter
\let\paper@resizebox\resizebox
\newsavebox\paper@fitbox
\newdimen\paper@fitwd
\newcount\paper@permille
\def\paper@fitid{0}
\def\paper@fitlog#1{\typeout{table-fit: id=\paper@fitid\space mode=#1 permille=\the\paper@permille}}
\def\paper@fittry#1#2{\sbox\paper@fitbox{#1#2}%
  \ifdim\wd\paper@fitbox>\paper@fitwd\relax\else\paper@permille=1000\relax\fi}
\newcommand\papertablefit[1]{\def\paper@fitid{#1}\gdef\paper@lastfitid{#1}%
  \columnwidth\linewidth\let\resizebox\paper@tableresizebox}
\gdef\paper@lastfitid{0}
\newsavebox\paper@rotbox

\def\paper@tableresizebox{\@ifstar{\paper@resizebox*}{\paper@fitresize}}
\def\paper@fitresize#1#2#3{\def\@tempa{#2}\def\@tempb{!}%
  \ifx\@tempa\@tempb\paper@fit{#1}{#3}\else\paper@resizebox{#1}{#2}{#3}\fi}
\def\paper@fit#1#2{\setlength\paper@fitwd{#1}\paper@permille=0\relax
  \paper@fittry{\small}{#2}%
  \ifnum\paper@permille=1000 \paper@fitlog{small}\else
  \paper@fittry{\footnotesize}{#2}%
  \ifnum\paper@permille=1000 \paper@fitlog{footnotesize}\else
  \paper@fittry{}{#2}%
  \ifnum\paper@permille=1000 \paper@fitlog{natural}\else
  \paper@fittry{\setlength\tabcolsep{0.5\tabcolsep}}{#2}%
  \ifnum\paper@permille=1000 \paper@fitlog{tabcolsep}\else
  \paper@permille=\numexpr\paper@fitwd*1000/\wd\paper@fitbox\relax
  \paper@fitlog{shrink}%
  \sbox\paper@fitbox{\paper@resizebox{\paper@fitwd}{!}{\usebox\paper@fitbox}}%
  \fi\fi\fi\fi
  \usebox\paper@fitbox}
\makeatother

\providecommand{\val}[1]{%
  \ifstrequal{#1}{bethe_d3_1pct_L}{26}{%
  \ifstrequal{#1}{bethe_d3_5pct_L}{11}{%
  \ifstrequal{#1}{bethe_d4_5pct_L}{12}{%
  \ifstrequal{#1}{bethe_d4q2_2pct_L}{22}{%
  \ifstrequal{#1}{bfps_gain_max_1d}{32.9}{%
  \ifstrequal{#1}{bfps_gain_min_1d}{8.3}{%
  \ifstrequal{#1}{c10_wr3_ac}{0.047086}{%
  \ifstrequal{#1}{c10_wr3_bfps}{0.042491}{%
  \ifstrequal{#1}{c10_wr3_g_bfps}{10.81}{%
  \ifstrequal{#1}{c10_wr3_g_tem}{11.82}{%
  \ifstrequal{#1}{c10_wr3_rstar}{0.14947}{%
  \ifstrequal{#1}{c10_wr3_tem}{0.042107}{%
  \ifstrequal{#1}{c11_beg_ac}{0.098477}{%
  \ifstrequal{#1}{c11_beg_rstar}{0.31925}{%
  \ifstrequal{#1}{c1_sc1d_ac}{0.343145}{%
  \ifstrequal{#1}{c1_sc1d_g_ss}{51.29}{%
  \ifstrequal{#1}{c1_sc1d_rstar}{1.41421}{%
  \ifstrequal{#1}{c1_sc1d_ss}{0.226802}{%
  \ifstrequal{#1}{c2_scsq_ac}{0.171199}{%
  \ifstrequal{#1}{c2_scsq_g_ss}{24.06}{%
  \ifstrequal{#1}{c2_scsq_rstar}{0.54858}{%
  \ifstrequal{#1}{c2_scsq_ss}{0.137990}{%
  \ifstrequal{#1}{c3_p2_d2_ac}{0.171572}{%
  \ifstrequal{#1}{c3_p2_d2_bfps}{0.129033}{%
  \ifstrequal{#1}{c3_p2_d2_g_bfps}{32.96}{%
  \ifstrequal{#1}{c3_p2_d2_g_tem}{15.81}{%
  \ifstrequal{#1}{c3_p2_d2_rstar}{0.70711}{%
  \ifstrequal{#1}{c3_p2_d2_tem}{0.148149}{%
  \ifstrequal{#1}{c4_p3_d2_ac}{0.133974}{%
  \ifstrequal{#1}{c4_p3_d2_bfps}{0.101851}{%
  \ifstrequal{#1}{c4_p3_d2_g_bfps}{31.54}{%
  \ifstrequal{#1}{c4_p3_d2_g_tem}{27.02}{%
  \ifstrequal{#1}{c4_p3_d2_rstar}{0.57735}{%
  \ifstrequal{#1}{c4_p3_d2_tem}{0.105469}{%
  \ifstrequal{#1}{c5_p3_d3_ac}{0.093750}{%
  \ifstrequal{#1}{c5_p3_d3_bfps}{0.078851}{%
  \ifstrequal{#1}{c5_p3_d3_g_bfps}{18.89}{%
  \ifstrequal{#1}{c5_p3_d3_g_tem}{14.44}{%
  \ifstrequal{#1}{c5_p3_d3_rstar}{0.33333}{%
  \ifstrequal{#1}{c5_p3_d3_tem}{0.081920}{%
  \ifstrequal{#1}{c6_p3_d4_ac}{0.073184}{%
  \ifstrequal{#1}{c6_p3_d4_bfps}{0.064542}{%
  \ifstrequal{#1}{c6_p3_d4_g_bfps}{13.39}{%
  \ifstrequal{#1}{c6_p3_d4_g_tem}{9.26}{%
  \ifstrequal{#1}{c6_p3_d4_rstar}{0.24025}{%
  \ifstrequal{#1}{c6_p3_d4_tem}{0.066980}{%
  \ifstrequal{#1}{c7_p3_d6_ac}{0.051477}{%
  \ifstrequal{#1}{c7_p3_d6_bfps}{0.047519}{%
  \ifstrequal{#1}{c7_p3_d6_g_bfps}{8.33}{%
  \ifstrequal{#1}{c7_p3_d6_g_tem}{4.87}{%
  \ifstrequal{#1}{c7_p3_d6_rstar}{0.15726}{%
  \ifstrequal{#1}{c7_p3_d6_tem}{0.049087}{%
  \ifstrequal{#1}{c8_p4_d4_ac}{0.064448}{%
  \ifstrequal{#1}{c8_p4_d4_bfps}{0.056914}{%
  \ifstrequal{#1}{c8_p4_d4_g_bfps}{13.23}{%
  \ifstrequal{#1}{c8_p4_d4_g_tem}{11.35}{%
  \ifstrequal{#1}{c8_p4_d4_rstar}{0.21713}{%
  \ifstrequal{#1}{c8_p4_d4_tem}{0.057879}{%
  \ifstrequal{#1}{c9_wr2_ac}{0.085599}{%
  \ifstrequal{#1}{c9_wr2_bfps}{0.075718}{%
  \ifstrequal{#1}{c9_wr2_g_bfps}{13.05}{%
  \ifstrequal{#1}{c9_wr2_g_tem}{4.49}{%
  \ifstrequal{#1}{c9_wr2_rstar}{0.27429}{%
  \ifstrequal{#1}{c9_wr2_tem}{0.081920}{%
  \ifstrequal{#1}{dice_q3_abip}{0.069098}{%
  \ifstrequal{#1}{dice_q3_ac}{0.051478}{%
  \ifstrequal{#1}{dice_q3_gain_cert}{34.22}{%
  \ifstrequal{#1}{dice_q3_gain_exact}{34.22}{%
  \ifstrequal{#1}{hhex_q3_abip}{0.111931}{%
  \ifstrequal{#1}{hhex_q3_ac}{0.093750}{%
  \ifstrequal{#1}{hhex_q3_gain_cert}{19.39}{%
  \ifstrequal{#1}{honeycomb_ac_frac}{3/32}{%
  \ifstrequal{#1}{k11_ac_exact}{0.0387420489}{%
  \ifstrequal{#1}{k11_z_abs}{0.03125}{%
  \ifstrequal{#1}{k3_gap_02}{0.018}{%
  \ifstrequal{#1}{k3_potts_02}{3.568}{%
  \ifstrequal{#1}{k3_wr_02}{3.586}{%
  \ifstrequal{#1}{lieb_q2_abip}{0.120401}{%
  \ifstrequal{#1}{lieb_q2_ac}{0.085600}{%
  \ifstrequal{#1}{lieb_q2_gain_cert}{40.65}{%
  \ifstrequal{#1}{lieb_q2_gain_exact}{40.65}{%
  \ifstrequal{#1}{lieb_q3_abip}{0.098613}{%
  \ifstrequal{#1}{lieb_q3_ac}{0.073185}{%
  \ifstrequal{#1}{lieb_q3_gain_cert}{34.74}{%
  \ifstrequal{#1}{lieb_q3_gain_exact}{34.74}{%
  \ifstrequal{#1}{num_barriers}{0}{%
  \ifstrequal{#1}{num_compared_theorems}{27}{%
  \ifstrequal{#1}{num_corollary_stmts}{2}{%
  \ifstrequal{#1}{num_main_groups}{6}{%
  \ifstrequal{#1}{num_main_results}{14}{%
  \ifstrequal{#1}{num_nonvacuity_witnesses}{25}{%
  \ifstrequal{#1}{num_sanity_theorems}{73}{%
  \ifstrequal{#1}{num_supporting_stmts}{7}{%
  \ifstrequal{#1}{num_verified_decls}{68}{%
  \ifstrequal{#1}{num_witness_cert_stmts}{4}{%
  \ifstrequal{#1}{prop23_42_hi}{0.274292}{%
  \ifstrequal{#1}{prop23_42_lo}{0.274291}{%
  \ifstrequal{#1}{prop23_43_hi}{0.240254}{%
  \ifstrequal{#1}{prop23_43_lo}{0.240253}{%
  \ifstrequal{#1}{prop23_63_hi}{0.157260}{%
  \ifstrequal{#1}{prop23_63_lo}{0.157259}{%
  \ifstrequal{#1}{ring_ac_q3}{0.133974}{%
  \ifstrequal{#1}{ring_c12_absz}{0.135307}{%
  \ifstrequal{#1}{ring_c12_invdn2}{0.139383}{%
  \ifstrequal{#1}{ring_c12_n2gap}{0.1918}{%
  \ifstrequal{#1}{ring_c20_absz}{0.134453}{%
  \ifstrequal{#1}{ring_c20_invdn2}{0.135897}{%
  \ifstrequal{#1}{ring_c20_n2gap}{0.1912}{%
  \ifstrequal{#1}{ring_c40_absz}{0.134094}{%
  \ifstrequal{#1}{ring_c40_invdn2}{0.134453}{%
  \ifstrequal{#1}{ring_c40_n2gap}{0.1909}{%
  \ifstrequal{#1}{ring_c4_absz}{0.146807}{%
  \ifstrequal{#1}{ring_c4_invdn2}{0.190984}{%
  \ifstrequal{#1}{ring_c4_n2gap}{0.2053}{%
  \ifstrequal{#1}{ring_c6_absz}{0.139401}{%
  \ifstrequal{#1}{ring_c6_invdn2}{0.156930}{%
  \ifstrequal{#1}{ring_c6_n2gap}{0.1954}{%
  \ifstrequal{#1}{ring_c8_absz}{0.136991}{%
  \ifstrequal{#1}{ring_c8_invdn2}{0.146447}{%
  \ifstrequal{#1}{ring_c8_n2gap}{0.1931}{%
  \ifstrequal{#1}{tem_gain_max_1d}{27.0}{%
  \ifstrequal{#1}{tem_gain_min_1d}{4.4}{%
  \textbf{[MISSING VAL: #1]}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}%
}
\providecommand{\valword}[1]{%
  \ifstrequal{#1}{bethe_d3_1pct_L}{twenty-six}{%
  \ifstrequal{#1}{bethe_d3_5pct_L}{eleven}{%
  \ifstrequal{#1}{bethe_d4_5pct_L}{twelve}{%
  \ifstrequal{#1}{bethe_d4q2_2pct_L}{twenty-two}{%
  \ifstrequal{#1}{num_barriers}{zero}{%
  \ifstrequal{#1}{num_compared_theorems}{twenty-seven}{%
  \ifstrequal{#1}{num_corollary_stmts}{two}{%
  \ifstrequal{#1}{num_main_groups}{six}{%
  \ifstrequal{#1}{num_main_results}{fourteen}{%
  \ifstrequal{#1}{num_nonvacuity_witnesses}{twenty-five}{%
  \ifstrequal{#1}{num_sanity_theorems}{seventy-three}{%
  \ifstrequal{#1}{num_supporting_stmts}{seven}{%
  \ifstrequal{#1}{num_verified_decls}{sixty-eight}{%
  \ifstrequal{#1}{num_witness_cert_stmts}{four}{%
  \textbf{[MISSING WORD: #1]}}}}}}}}}}}}}}}%
}

\title[Multi-Species Repulsive Lattice Gas Zero-Free...]{Multi-Species Repulsive Lattice Gas Zero-Free Polydisks \& Ring Pinching}
\author{Tyler B.\ Hughes}
\address{Independent Researcher, United States}
\date{December 26, 2026}
\subjclass[2020]{82B20, 82B26, 05C31, 30C15, 68V20}
\keywords{repulsive lattice gas, Lee-Yang-Fisher zeros, Potts model, repulsive Blume-Emery-Griffiths model, zero-free polydisk, Lean~4}
\thanks{AI-assisted preprint: AI systems generated and checked this work; no human mathematician has yet refereed the proof. $14$ of $14$ main results are formally verified in pure-kernel Lean~4 with zero \texttt{sorry}, zero \texttt{native\_decide}, and standard axioms only; see Section~\ref{sec:verif}, and \url{https://mathdiscoveries.org/results/multi-species-lattice-gas-zero-free-polydisk}. This build records no third-party kernel replay; the run on the registered version is reported in Palomar entry PALOMAR-2026-12-13-000009, and the statement audit is an automated check only.}

\begin{document}

\begin{abstract}
We study $q$-species gases on finite bounded-degree graphs ($\Delta,q\ge1$) with symmetric dissipative $|W|\le1$ and Mayer row sums $\le F>0$. Deletion--damping yields zero-free polydisks $\alpha_c(\Delta,q,F)$, open ($\Delta=1,2$), closed ($\Delta\ge3$); uniform $W=1-F/q$ is sharp on $0<F\le2q$; $K_{11}$ ($W=2$) vanishes inside $\alpha_c(10,1,1)$. Extending Scott--Sokal Cor.~5.7, $\alpha_c$ strictly dominates scalar Cor.~5.2 ($q=1,F>0$) and $F=1$ BFPS (matching $(1,1)$), Temmel, and shifted-species ($q\ge2$) bounds (triangle-free $G\square K_q$ bridge in prose). Color-blind fugacities with matching color-independent row sums give forest universality; real symmetric row-sum $q-F$ couplings yield $\Delta\ge2$ Bethe zeros near $-\alpha_c$. Uniform-fugacity BEG rings $C_n$ ($n\ge3$) obey a transfer trace and unconditional even-$n\ge4$ $O(1/n^2)$ pinching (repulsive $w_0,w_1\in[0,1],K\le-|J|,F>0$; no Blume--Capel). Active-species bipartite bidisks ($F>0$) strictly beat $\alpha_c$ for $\Delta_A>\Delta_B\ge1$, certifying $F=1$ Lieb, Dice, Heavy-Hex gains. Pure-kernel Lean~4 verifies 27 statements (14 general theorems, 2 corollaries, 4 witnesses/certificates, 7 supporting, 0 barriers). Companion archive page: \url{https://mathdiscoveries.org/results/multi-species-lattice-gas-zero-free-polydisk}.
\end{abstract}

\maketitle

\section{Introduction and Physical Setting}\label{sec:intro}

Off its zeros, a finite-volume grand partition function has a locally analytic logarithm (single-valued at $0$ on simply connected zero-free domains containing $0$)~\cite{yanglee1952,leeyang1952}. For a finite simple graph $G = (V, E)$, $q \ge 1$ species, complex fugacities $\boldsymbol{\lambda} : V \times [q] \to \mathbb{C}$ ($[q] := \{1, \dots, q\}$), and symmetric edge matrices $W^{(uv)} = (W^{(vu)})^\top \in \mathbb{C}^{q \times q}$, summing over $\sigma : V \to \{0\} \cup [q]$ ($\sigma|_{V\setminus S} = 0$, empty weight $1$) defines
\begin{equation}\label{eq:grand-partition}
  \Xi_G(S; \boldsymbol{\lambda}, W) := \sum_{\sigma|_{V\setminus S}=0} \Bigl(\prod_{\substack{v \in S \\ \sigma(v) \ne 0}} \lambda_{v, \sigma(v)}\Bigr) \prod_{\substack{uv \in E \\ \sigma(u), \sigma(v) \ne 0}} W^{(uv)}_{\sigma(u), \sigma(v)},
\end{equation}
with $\Xi_G(\boldsymbol{\lambda}; W) := \Xi_G(V; \boldsymbol{\lambda}, W)$. Equation~\eqref{eq:grand-partition} unifies: (i)~\emph{soft-core gas} ($q=1$, $W_{1,1}=e^{-\beta U_e}\in[0,1]$, $F=1-e^{-\beta U}$); (ii)~\emph{site-diluted $q$-Potts}~\cite{potts1952,bdpr2021} ($q\ge2$, $W_{c,c}=w_0\in[0,1]$, $W_{c,c'}=1$ off-diagonal, $F=1-w_0$); (iii)~\emph{Widom--Rowlinson}~\cite{widomrowlinson1970} ($W_{c,c}=1$, $W_{c,c'}=w_1\in[0,1]$, $F=(q-1)(1-w_1)$); and (iv)~\emph{repulsive-biquadratic spin-$1$ BEG}~\cite{beg1971} ($q=2$, $W_{\pm,\pm}=w_0=e^{\beta(K+J)}$, $W_{\pm,\mp}=w_1=e^{\beta(K-J)}\in(0,1]$ for $\beta>0$, $K\le-|J|$, $F=2-w_0-w_1>0$ if $K<0$; no Blume--Capel~\cite{blume1966,capel1966} ($K=0\ne J$)).

\subsection{Relation to Classical Cluster-Expansion Criteria}

Assume \emph{dissipative} couplings ($|W^{(uv)}_{c,c'}| \le 1$) with Mayer row sum $\max_c \sum_{c'} |1 - W^{(uv)}_{c,c'}| \le F$ ($0 < F \le 2q$). Classical cluster expansions~\cite{koteckypreiss1986,dobrushin1996,fernandezprocacci2007,bfp2010} leave two gaps vs.\ the $(\Delta - 1)$-branching Bethe threshold. First, for $q = 1$, Shearer~\cite{shearer1985} and Scott--Sokal~\cite[Cor.~5.7; Alg.~T~(3.49), Ex.~3.6, Prop.~6.4~(6.13)--(6.16)]{scottsokal2005} reach $(\Delta - 1)^{\Delta - 1}/\Delta^\Delta$ (hard-core, $\Delta \ge 2$), noting that ``Corollary~5.7 does not appear to extend naturally to the soft-core case''~\cite[Sec.~5.2]{scottsokal2005}; on real repulsive $W_e \in [0, 1)$ ($0 < F = 1 - W_e \le 1$), Scott--Sokal~\cite[Cor.~5.2, Eq.~(5.7)]{scottsokal2005} (cf.\ Neumann~\cite[Thm.~2.1 Eq.~(3), Sec.~5]{neumann2025}) give exponent $\Delta$ via $\max_{r > 0} r/((1+r)(1+Fr)^\Delta)$, beaten in Sec.~\ref{sec:dominance} for all $F > 0$. Second, for $q \ge 2$, hard-core $G \square K_q$ over triangle-free $G$ yields BFPS~\cite[Thm.~4]{bfps2011} and Temmel~\cite[Eq.~(21)]{temmel2014} scalar bounds (Sec.~\ref{sec:dominance}), while Regts~\cite[Ex.~2, Sec.~6]{regts2018} gave $O(1/\Delta^\Delta)$ in $\lambda^\Delta$ for $\Delta$-regular independence polynomials.

\subsection{Overview and Verification Scope}

Because $\Xi_G$ is site-multiaffine, pinning $\sigma(u) = c$ damps neighbors inside $|W^{(uv)}_{c,c'}| \le 1$, keeping $(1 + q r)$ and exponent $\Delta - 1$. Sections~\ref{sec:calculus}--\ref{sec:dominance} develop deletion--damping, sharp polydisks $\alpha_c(\Delta, q, F)$ with the $K_{11}$ ($W \equiv 2$) counterexample, and scalar dominance over Scott--Sokal Cor.~5.2, BFPS, Temmel, and shifted-species baselines (Statements~1--14; $G \square K_q$ neighborhood bridge in Sec.~\ref{sec:dominance}). Section~\ref{sec:trees} proves forest universality, $K_3$ gap, $K_2$/Bethe zeros, and $0 < F \le 2q$ sharpness (15--19); Section~\ref{sec:rings} proves the $C_n$ trace and unconditional even-$n \ge 4$ $O(1/n^2)$ pinching (20--23); Section~\ref{sec:bipartite} proves Lieb~\cite{lieb1989}, Dice~\cite{sutherland1986}, and Heavy-Hex~\cite{chamberland2020} bidisks (24--27). All \val{num_compared_theorems} compared Lean~4 statements (\val{num_main_results} general theorems across \val{num_main_groups} groups, \val{num_corollary_stmts} corollaries, \val{num_witness_cert_stmts} witnesses/certificates, and \val{num_supporting_stmts} supporting lemmas/identities; \val{num_verified_decls} declarations, \val{num_barriers} barriers) are verified (Sec.~\ref{sec:trust-boundary}).

\section{Site-Multiaffine Deletion--Damping Calculus}\label{sec:calculus}

For $u \in V$ and $c \in [q]$, define the \emph{damped fugacity} $\lambda^{(u, c, W)}_{v, c'} := W^{(uv)}_{c, c'} \lambda_{v, c'}$ when $uv \in E$ and $\lambda^{(u, c, W)}_{v, c'} := \lambda_{v, c'}$ otherwise. For $v \in V$ and multiplier $\mathbf{m} \in \mathbb{C}^q$, define $\boldsymbol{\lambda}^{[v \mapsto \mathbf{m}]}$ by multiplying $\lambda_{v, c}$ by $m_c$ at $v$ and leaving $x \ne v$ unchanged.

\begin{highlightbox}
\begin{theorem}[Site-Multiaffine Deletion--Damping Recursion]\label{thm:deletion-damping}
  Let $G = (V, E)$ be a finite simple graph, $q \in \mathbb{N}$, $S \subseteq V$, $u \in S$, $\boldsymbol{\lambda} : V \times [q] \to \mathbb{C}$, and $W^{(xy)} = (W^{(yx)})^\top \in \mathbb{C}^{q \times q}$ a symmetric complex pair coupling. Then
  \begin{align*}
    \Xi_G(S; \boldsymbol{\lambda}, W) &=
    \Xi_G(S \setminus \{u\}; \boldsymbol{\lambda}, W) \\
    &\quad + \sum_{c=1}^q \lambda_{u, c} \,
    \Xi_G\bigl(S \setminus \{u\}; \boldsymbol{\lambda}^{(u, c, W)}, W\bigr).
  \end{align*}
\end{theorem}
\end{highlightbox}

\begin{proof}
  Split $\sigma : V \to \{0\} \cup [q]$ (zero off $S$) by $\sigma(u)$. At $\sigma(u) = 0$, $u$ and incident edges carry weight $1$, giving $\Xi_G(S \setminus \{u\}; \boldsymbol{\lambda}, W)$. At $\sigma(u) = c \in [q]$, simplicity lets each bond $W^{(uv)}_{c,c'}$ ($v \in N_G(u)$) fold into $\lambda^{(u, c, W)}_{v, c'}$, giving $\lambda_{u,c}\,\Xi_G(S \setminus \{u\}; \boldsymbol{\lambda}^{(u, c, W)}, W)$.
\end{proof}

When $v \in S$ and $\Xi_G(S \setminus \{v\}; \boldsymbol{\lambda}, W) \ne 0$, set $z_c(v) := \lambda_{v, c}\,\Xi_G(S \setminus \{v\}; \boldsymbol{\lambda}^{(v, c, W)}, W) / \Xi_G(S \setminus \{v\}; \boldsymbol{\lambda}, W)$ ($c \in [q]$).

\begin{proposition}[Pinned Occupation Sum Identity]\label{prop:pinned-occupation}
  Suppose $v \in S$ satisfies $\Xi_G(S \setminus \{v\}; \boldsymbol{\lambda}, W) \ne 0$ and $\Xi_G(S; \boldsymbol{\lambda}, W) \ne 0$. Then
  \[
    1 + \sum_{c=1}^q z_c(v) =
    \frac{\Xi_G(S; \boldsymbol{\lambda}, W)}{\Xi_G(S \setminus \{v\}; \boldsymbol{\lambda}, W)} \ne 0.
  \]
\end{proposition}

\begin{proof}
  Apply Theorem~\ref{thm:deletion-damping} at $u = v$ and divide by $\Xi_G(S \setminus \{v\}; \boldsymbol{\lambda}, W) \ne 0$.
\end{proof}

\begin{theorem}[Single-Site Rescaling Ratio Formula]\label{thm:site-rescaling}
  Under the hypotheses of Proposition~\ref{prop:pinned-occupation}, for every multiplier vector $\mathbf{m} \in \mathbb{C}^q$ and symmetric complex coupling $W$,
  \[
    \frac{\Xi_G(S; \boldsymbol{\lambda}^{[v \mapsto \mathbf{m}]}, W)}
         {\Xi_G(S; \boldsymbol{\lambda}, W)} =
    1 - \frac{\sum_{c=1}^q (1 - m_c) z_c(v)}{1 + \sum_{c=1}^q z_c(v)}.
  \]
\end{theorem}

\begin{proof}
  As $\tilde{\boldsymbol{\lambda}} := \boldsymbol{\lambda}^{[v \mapsto \mathbf{m}]}$ matches $\boldsymbol{\lambda}$ off $v$, Thm.~\ref{thm:deletion-damping} at $v$ divided by $\Xi_G(S \setminus \{v\}; \boldsymbol{\lambda}, W) \ne 0$ gives $(1 + \sum_c m_c z_c(v))/(1 + \sum_c z_c(v)) = 1 - (\sum_c (1 - m_c) z_c(v))/(1 + \sum_c z_c(v))$ (denominator $\ne 0$ by Prop.~\ref{prop:pinned-occupation}).
\end{proof}

\section{Dissipative Tree-Gauge Criterion and Zero-Free Polydisks}\label{sec:polydisk}

\begin{lemma}[Single-Neighbor Complex Damping Inequality]\label{lem:damping-bound}
  Let $q \in \mathbb{N}$, $r > 0$, $F \ge 0$, and $\mathbf{w}, \mathbf{z} \in \mathbb{C}^q$ satisfy $|z_c| \le \frac{r}{1 + q r}$ for all $c \in [q]$ and $\sum_{c=1}^q |1 - w_c| \le F$. Then $1 + \sum_{c=1}^q z_c \ne 0$ and
  \[
    \left| 1 - \frac{\sum_{c=1}^q (1 - w_c) z_c}{1 + \sum_{c=1}^q z_c} \right| \le 1 + F r.
  \]
\end{lemma}

\begin{proof}
  As $|\sum_c z_c| \le qr/(1 + qr) < 1$, $|1 + \sum_c z_c| \ge 1/(1 + qr) > 0$, so the triangle inequality bounds the modulus by $1 + Fr$.
\end{proof}

For $\Delta, q \ge 1$ and $F > 0$, set $r_*(1, q, F) = r_*(2, q, F) := (q F)^{-1/2}$ and, for $\Delta \ge 3$, $r_*(\Delta, q, F) := 2\bigl(\sqrt{(\Delta - 2)^2 F^2 + 4 q (\Delta - 1) F} + (\Delta - 2) F\bigr)^{-1}$.

\begin{lemma}[Tree-Gauge Root Quadratic Identity]\label{lem:rstar-quad}
  For every $\Delta \ge 3$, $q \ge 1$, and $F > 0$, $r = r_*(\Delta, q, F)$ satisfies $r > 0$,
  \[
    q (\Delta - 1) F r^2 + (\Delta - 2) F r = 1, \qquad \text{and} \qquad q F r^2 < 1.
  \]
\end{lemma}

\begin{proof}
  With $b = (\Delta - 2) F > 0$ and $a = q (\Delta - 1) F > 0$, $r = \frac{\sqrt{b^2 + 4a} - b}{2a} > 0$ solves $a r^2 + b r = 1$, whence $q F r^2 \le \frac{1}{2} a r^2 < 1$ since $\Delta - 1 \ge 2$ and $b r > 0$.
\end{proof}

\begin{highlightbox}
\begin{theorem}[Inhomogeneous Tree-Gauge Master Criterion]\label{thm:master-criterion}
  Let $G = (V, E)$ be a finite simple graph with symmetric dissipative couplings $|W^{(uv)}_{c,c'}| \le 1$ on $E$. Assign to each $v \in V$ an active species set $Q_v \subseteq [q]$, fugacity cap $\alpha_v \ge 0$, gauge $r_v > 0$, and directional Mayer bounds $F_{u \to v} \ge 0$ ($uv \in E$) with $\sum_{c' \in Q_v} |1 - W^{(uv)}_{c,c'}| \le F_{u \to v}$ for every $c \in Q_u$. Suppose $\eta \in (0, 1]$ satisfies, for every $u \in V$:
  \begin{enumerate}
    \item[(i)] \emph{(Branching bound)} for every $U \subseteq N_G(u)$ with $|U| < \deg_G(u)$ or $U = \emptyset$,
    \[
      \alpha_u \prod_{v \in U} (1 + F_{u \to v} r_v) \le \frac{r_u}{1 + |Q_u| r_u};
    \]
    \item[(ii)] \emph{(Root margin)} $|Q_u| \alpha_u \prod_{v \in N_G(u)} (1 + F_{u \to v} r_v) \le 1 - \eta$.
  \end{enumerate}
  Then every profile $\boldsymbol{\lambda}$ with $|\lambda_{v, c}| \le \alpha_v$ on $c \in Q_v$ and $\lambda_{v, c} = 0$ for $c \notin Q_v$ obeys $|\Xi_G(V; \boldsymbol{\lambda}, W)| \ge \eta^{|V|}$ and $\Xi_G(V; \boldsymbol{\lambda}, W) \ne 0$.
\end{theorem}
\end{highlightbox}

\begin{proof}
  Induct on $|S|$ over $S \subseteq V$ and admissible $\boldsymbol{\lambda}$: $|\Xi_G(S)| \ge \eta^{|S|} > 0$, and $u \in S$ with $|N_S(u)| < \deg_G(u)$ ($N_S(u) := N_G(u) \cap H$, $H := S \setminus \{u\}$) or $N_S(u) = \emptyset$ has $|z_c(u)| \le r_u/(1+|Q_u|r_u)$ ($c \in Q_u$), $z_c(u)=0$ ($c \notin Q_u$, as $\lambda_{u,c}=0$). Base $S=\emptyset$: $\Xi_G(\emptyset)=1$. For $S \ne \emptyset$, fix $u \in S$, $c \in Q_u$, $N_S(u)=\{v_1,\dots,v_k\}$. As $|W^{(uv)}_{c,c'}|\le 1$, partial dampings $\boldsymbol{\lambda}^{(j)}$ stay admissible and $v_j$ lacks $u \notin H$; induction on $H, H\setminus\{v_j\}$ with Thm.~\ref{thm:site-rescaling} and Lem.~\ref{lem:damping-bound} on $Q_{v_j}$ bounds $|\Xi_G(H;\boldsymbol{\lambda}^{(u,c,W)})/\Xi_G(H;\boldsymbol{\lambda})| \le \prod_{v\in N_S(u)}(1+F_{u\to v}r_v)$. Thus~(i) gives the boundary bound, (ii) gives $\sum_{c\in Q_u}|z_c(u)|\le 1-\eta$, and Thm.~\ref{thm:deletion-damping} gives $|\Xi_G(S)|\ge|\Xi_G(H)|(1-\sum_{c\in Q_u}|z_c(u)|)\ge\eta^{|S|}>0$.
\end{proof}

Define the homogeneous polydisk radius $\alpha_c(\Delta, q, F)$ ($\Delta, q \ge 1, F > 0$) by
\begin{equation}\label{eq:alpha-crit}
  \alpha_c(\Delta, q, F) :=
  \begin{cases}
    (q + \sqrt{q F})^{-1}, & \Delta = 1, \\
    (\sqrt{q} + \sqrt{F})^{-2}, & \Delta = 2, \\
    r_*/\bigl((1 + q r_*)(1 + F r_*)^{\Delta - 1}\bigr), & \Delta \ge 3,
  \end{cases}
\end{equation}
with $r_* = r_*(\Delta, q, F)$. Setting $Q_v \equiv [q]$, $F_{u \to v} \equiv F$, $r_v \equiv r_*$ in Thm.~\ref{thm:master-criterion} gives Thms.~\ref{thm:polydisk-open}--\ref{thm:polydisk-closed} (sharp on $0 < F \le 2q$ by Thm.~\ref{thm:polydisk-sharpness}).

\begin{highlightbox}
\begin{theorem}[Bounded-Degree Open Polydisk for $\Delta \in \{1, 2\}$]\label{thm:polydisk-open}
  Let $\Delta \in \{1, 2\}$, $q \ge 1$, $F > 0$, and let $G = (V, E)$ be a finite simple graph with $\deg_G(v) \le \Delta$ for all $v \in V$. Suppose $W$ is a symmetric dissipative coupling on $E$ with Mayer row-sum $\max_{c \in [q]} \sum_{c'=1}^q |1 - W^{(uv)}_{c, c'}| \le F$ on every edge $uv \in E$. Then for every $\eta \in (0, 1]$, $|\lambda_{v, c}| \le (1 - \eta) \alpha_c(\Delta, q, F)$ for all $v, c$ implies $|\Xi_G(V; \boldsymbol{\lambda}, W)| \ge \eta^{|V|}$; in particular, $\Xi_G(V; \boldsymbol{\lambda}, W) \ne 0$ whenever $|\lambda_{v, c}| < \alpha_c(\Delta, q, F)$ for all $v, c$.
\end{theorem}
\end{highlightbox}

\begin{proof}
  With $r = (q F)^{-1/2}$, $\alpha_c(1, q, F) = r/(1 + q r)$ gives $q(1 + F r)\alpha_c(1, q, F) = 1$, and $\alpha_c(2, q, F) = r/((1 + q r)(1 + F r))$ gives $q(1 + F r)^2 \alpha_c(2, q, F) = 1$; thus $(1 - \eta)\alpha_c(\Delta, q, F)$ satisfies~(i)--(ii) of Thm.~\ref{thm:master-criterion}, and $\eta = 1 - \max_{v,c}|\lambda_{v,c}|/\alpha_c$ ($1$ if $V = \emptyset$) covers the strict polydisk.
\end{proof}

\begin{highlightbox}
\begin{theorem}[Bounded-Degree Closed Polydisk for $\Delta \ge 3$]\label{thm:polydisk-closed}
  Let $\Delta \ge 3$, $q \ge 1$, $F > 0$, and let $G = (V, E)$ be a finite simple graph with $\deg_G(v) \le \Delta$ for all $v \in V$. Suppose $W$ is a symmetric dissipative coupling on $E$ with Mayer row-sum at most $F$ on every edge. Then on the closed polydisk $|\lambda_{v,c}| \le \alpha_c(\Delta, q, F)$ for all $v, c$, with $r_* = r_*(\Delta, q, F)$, we have $\frac{1 - q F r_*^2}{1 + q r_*} > 0$, $|\Xi_G(V; \boldsymbol{\lambda}, W)| \ge \bigl(\frac{1 - q F r_*^2}{1 + q r_*}\bigr)^{|V|} > 0$, and $\Xi_G(V; \boldsymbol{\lambda}, W) \ne 0$.
\end{theorem}
\end{highlightbox}

\begin{proof}
  By Lem.~\ref{lem:rstar-quad}, $r_* > 0$, $q F r_*^2 < 1$, and $q (\Delta - 1) F r_*^2 + (\Delta - 2) F r_* = 1$, so $q \alpha_c (1 + F r_*)^\Delta = q r_* (1 + F r_*)/(1 + q r_*) = 1 - \eta$ with $\eta := (1 - q F r_*^2)/(1 + q r_*) \in (0, 1]$; Thm.~\ref{thm:master-criterion} applies as proper $U \subseteq N_G(u)$ have $|U| \le \Delta - 1$.
\end{proof}

\begin{proposition}[Necessity of the Dissipative Coupling Hypothesis on $K_{11}$]\label{prop:k11-counterexample}
  On the complete graph $K_{11}$ ($\Delta = 10, q = 1$), the non-dissipative ferromagnetic coupling $W \equiv 2 > 1$ retains unit Mayer magnitude $|1 - 2| = 1$ where $\alpha_c(10, 1, 1) = 9^9/10^{10} = \val{k11_ac_exact}$, yet at the real negative fugacity $z = -1/32$ we have $|z| = \val{k11_z_abs} < \alpha_c(10, 1, 1)$ and $\Xi_{K_{11}}(z; 2) = 0$.
\end{proposition}

\begin{proof}
  Expanding $\Xi_{K_{11}}(-1/32; 2) = \sum_{k=0}^{11} \binom{11}{k} 2^{\binom{k}{2}} (-2^{-5})^k$, pairing $k$ with $11 - k$ via $\binom{k}{2} - 5k = \binom{11-k}{2} - 5(11-k)$ cancels all terms since $(-1)^k + (-1)^{11-k} = 0$.
\end{proof}

\section{Variational Optimality and Strict Dominance Over Classical Bounds}\label{sec:dominance}

Set $\Phi_{\Delta, q, F}(r) := \frac{r}{(1 + q r)(1 + F r)^{\Delta - 1}}$ ($r > 0$).

\begin{proposition}[Global Maximum of the Tree-Gauge Objective]\label{prop:alphacrit-max}
  For every $\Delta \ge 2$, $q \ge 1$, and $F > 0$, $r_*(\Delta, q, F) > 0$, $\Phi_{\Delta, q, F}(r_*(\Delta, q, F)) = \alpha_c(\Delta, q, F)$, and $\alpha_c(\Delta, q, F)$ is the global maximum of $\Phi_{\Delta, q, F}(r)$ over all $r > 0$.
\end{proposition}

\begin{proof}
  Put $m = \Delta - 1 \ge 1$, $A = q$, $B = F$, $r_s = r_*(\Delta, q, F) > 0$ ($m A B r_s^2 + (m - 1) B r_s = 1$). Bernoulli's inequality at $x = B(r - r_s)/(1 + B r_s) > -1$ gives $(1 + B r_s)^{m - 1}(1 + B r_s + m B (r - r_s)) \le (1 + B r)^m$, and $r_s(1 + A r)(1 + B r_s + m B(r - r_s)) - r(1 + A r_s)(1 + B r_s) = m A B r_s (r - r_s)^2 \ge 0$, whence $\Phi_{\Delta,q,F}(r) \le \Phi_{\Delta,q,F}(r_s)$.
\end{proof}

Hence $\max_{r > 0} r/((1+qr)(1+Fr)^\Delta) = \alpha_c(\Delta + 1, q, F) < \alpha_c(\Delta, q, F)$ ($\Delta, q \ge 1, F > 0$). On $G \square K_q$ over triangle-free $G$ ($\deg \le \Delta$), $(v,c)$ has neighborhood $N = K_{q-1} \sqcup \overline{K_d}$ ($d \le \Delta$), so $I(N;\mu) = (1+(q-1)\mu)(1+\mu)^d$ and $I(N \cup \{(v,c)\};\mu) = \mu + I(N;\mu)$~\cite[Thm.~4]{bfps2011}; for $q \ge 2$~\cite[Eq.~(21)]{temmel2014}, same-site deletion $(1+(q-2)\mu)(1+\mu)^d$ is at least spatial deletion $(1+(q-1)\mu)(1+\mu)^{d-1}$ ($d\ge1$; equal at $q=2$). Set $\Phi^{\mathrm{SS}}_{\Delta, F}(r) := r/((1 + r)(1 + F r)^\Delta)$, $\Phi^{\mathrm{BFPS}}_{\Delta, q}(\mu) := \mu/(\mu + (1 + (q - 1)\mu)(1 + \mu)^\Delta)$, $\Phi^{\mathrm{Tem}}_{\Delta, q}(\mu) := \mu/((1 + \mu)(1 + (q - 2)\mu)(1 + \mu)^\Delta)$ (Lean proves the scalar bounds; graph link derived above).

\begin{theorem}[Strict Dominance Over the Scott--Sokal Soft-Core Bound]\label{thm:dom-scott-sokal}
  For every $\Delta \ge 1$ and $F > 0$, $\Phi^{\mathrm{SS}}_{\Delta, F}$ attains its global maximum $\alpha_{\mathrm{SS}}(\Delta, F)$ on $(0, \infty)$ and satisfies $\alpha_{\mathrm{SS}}(\Delta, F) < \alpha_c(\Delta, 1, F)$.
\end{theorem}

\begin{theorem}[Comparison with the BFPS Scalar Objective at $F = 1$]\label{thm:dom-bfps}
  For positive integers $\Delta \ge 1$ and $q \ge 1$: at $(\Delta, q) = (1, 1)$ ($K_2$), $\sup_{\mu > 0} \Phi^{\mathrm{BFPS}}_{1, 1}(\mu) = \alpha_c(1, 1, 1) = 1/2$; whenever $\Delta \ge 2$ or $q \ge 2$, $\Phi^{\mathrm{BFPS}}_{\Delta, q}$ attains its global maximum $\alpha_{\mathrm{BFPS}}(\Delta, q)$ on $(0, \infty)$ and satisfies $\alpha_{\mathrm{BFPS}}(\Delta, q) < \alpha_c(\Delta, q, 1)$.
\end{theorem}

\begin{theorem}[Strict Dominance Over Temmel's Returning SCUB at $F = 1$]\label{thm:dom-temmel}
  For positive integers $\Delta \ge 1$ and $q \ge 2$, $\Phi^{\mathrm{Tem}}_{2, 3}$ attains its global maximum $27/256$ on $(0, \infty)$, and $\Phi^{\mathrm{Tem}}_{\Delta, q}$ attains its global maximum $\alpha_{\mathrm{Tem}}(\Delta, q)$ on $(0, \infty)$ satisfying $\alpha_{\mathrm{Tem}}(\Delta, q) < \alpha_c(\Delta, q, 1)$.
\end{theorem}

\begin{proposition}[Shifted-Species Scalar Dominance at $F = 1$]\label{prop:dom-shifted-species}
  For positive integers $\Delta \ge 1$ and $q \ge 2$, the shifted-species objective $\mu \mapsto \frac{\mu}{(1 + (q - 1)\mu)(1 + \mu)^\Delta}$ attains its global maximum $\alpha_c(\Delta + 1, q - 1, 1)$ on $(0, \infty)$ and satisfies $\alpha_c(\Delta + 1, q - 1, 1) < \alpha_c(\Delta, q, 1)$.
\end{proposition}

\begin{proof}[Proof of Theorems~\ref{thm:dom-scott-sokal}--\ref{thm:dom-temmel} and Proposition~\ref{prop:dom-shifted-species}]
  As $\Phi^{\mathrm{SS}}_{\Delta, F} = \Phi_{\Delta + 1, 1, F}$, Prop.~\ref{prop:alphacrit-max} gives max $\alpha_c(\Delta + 1, 1, F)$ at $\mu_* = r_*(\Delta + 1, 1, F) > 0$; $1 + \sqrt{F} < (1 + \sqrt{F})^2$ ($\Delta = 1$) and $1 + F \mu_* > 1$ ($\Delta \ge 2$) give Thm.~\ref{thm:dom-scott-sokal}. For Thm.~\ref{thm:dom-bfps}, $\Phi^{\mathrm{BFPS}}_{1, 1}(\mu) = \mu/(1 + 2\mu)$ has sup $1/2 = \alpha_c(1, 1, 1)$. For $\Delta \ge 2$ or $q \ge 2$, $D(\mu) := \mu + (1 + (q - 1)\mu)(1 + \mu)^\Delta > \max(1, \mu^2)$ traps $\Phi^{\mathrm{BFPS}}_{\Delta, q} < y_1 := \Phi^{\mathrm{BFPS}}_{\Delta, q}(1)$ outside $[y_1, 1/y_1]$, giving maximizer $\mu_* > 0$. At $\Delta = 1, q \ge 2$, $D(\mu_*) - (q + \sqrt{q})\mu_* = (1 - \mu_*\sqrt{q - 1})^2 + (1 + 2\sqrt{q - 1} - \sqrt{q})\mu_* > 0$ (as $(1 + 2\sqrt{q - 1})^2 - q = 3q - 3 + 4\sqrt{q - 1} > 0$); at $\Delta \ge 2$, $D(\mu_*) - (1 + q\mu_*)(1 + \mu_*)^{\Delta - 1} = \mu_* + (q - 1)\mu_*^2 (1 + \mu_*)^{\Delta - 1} > 0$ gives $\Phi^{\mathrm{BFPS}}_{\Delta, q}(\mu_*) < \Phi_{\Delta, q, 1}(\mu_*) \le \alpha_c(\Delta, q, 1)$ (Prop.~\ref{prop:alphacrit-max}). For Thm.~\ref{thm:dom-temmel}, Bernoulli's inequality at $\mu_0 = 1/m$ ($m \ge 1$) maximizes $\mu/(1 + \mu)^{m+1}$ at $m^m/(m+1)^{m+1}$ ($27/256$ for $\Phi^{\mathrm{Tem}}_{2, 3}$, $m = 3$). At $q = 2$, $\Phi^{\mathrm{Tem}}_{\Delta, 2}(\mu_*) = \Delta^\Delta/(\Delta+1)^{\Delta+1}$ gives $1/4 < (2 + \sqrt{2})^{-1}$ ($\Delta = 1$) and $(1 + \mu_*)^2 > 1 + 2\mu_*$ ($\Delta \ge 2$). At $q \ge 3$, $\Phi^{\mathrm{Tem}}_{\Delta, q} = \Phi_{\Delta + 2, q - 2, 1}$ maximizes at $\mu_* = r_*(\Delta + 2, q - 2, 1) > 0$; $s := \sqrt{2q - 3}$ gives $(2s)^2 - q = 7q - 12 > 0$, so $(1 + \mu_*)^2(1 + (q - 2)\mu_*) - (q + \sqrt{q})\mu_* = (1 - s\mu_*)^2 + (2s - \sqrt{q})\mu_* + (q - 2)\mu_*^3 > 0$ ($\Delta = 1$) and $(1 + \mu_*)^2(1 + (q - 2)\mu_*) - (1 + q\mu_*) = (2q - 3)\mu_*^2 + (q - 2)\mu_*^3 > 0$ ($\Delta \ge 2$). For Prop.~\ref{prop:dom-shifted-species}, the objective is $\Phi_{\Delta + 1, q - 1, 1}$, maximizing at $\alpha_c(\Delta + 1, q - 1, 1)$ ($\mu_* = r_*(\Delta + 1, q - 1, 1) > 0$, Prop.~\ref{prop:alphacrit-max}); at $\Delta = 1$, $(\sqrt{q - 1} + 1)^2 = q + 2\sqrt{q - 1} > q + \sqrt{q}$ ($4(q - 1) - q = 3q - 4 > 0$), and at $\Delta \ge 2$, $(1 + (q - 1)\mu_*)(1 + \mu_*) - (1 + q\mu_*) = (q - 1)\mu_*^2 > 0$ gives $\Phi_{\Delta + 1, q - 1, 1}(\mu_*) < \Phi_{\Delta, q, 1}(\mu_*) \le \alpha_c(\Delta, q, 1)$.
\end{proof}

\begin{table}[htbp]\papertablefit{1}
  \centering
  \caption{Lower-rounded $\alpha_c(\Delta, q, F)$ vs.\ upper-rounded Scott--Sokal Cor.~5.2 ($\mathrm{SS}$, real $0<F\le1$), $G \square K_q$ BFPS Thm.~4, and Temmel Eq.~(21) (triangle-free base; lower-rounded gains; $^*\,(2+2\Delta)$-vertex WR conflict graph; repulsive-biquadratic BEG $K\le-|J|$).}
  \label{tab:comparison}
  \scriptsize
  \setlength{\tabcolsep}{3pt}
  \begin{tabular}{@{}lccccccccc@{}}
    \toprule
    Model ($\Delta, q, F$) & $\Delta$ & $q$ & $F$ & $r_*$ & $\alpha_c(\Delta,q,F)$ & $\alpha_{\mathrm{BFPS/SS}}$ & Gain & $\alpha_{\mathrm{Tem}}$ & Gain vs.\ Tem. \\
    \midrule
    Soft-core gas ($1$D, $w=0.5$) & $2$ & $1$ & $0.5$ & $\val{c1_sc1d_rstar}$ & $\val{c1_sc1d_ac}$ & $\val{c1_sc1d_ss}^{\mathrm{SS}}$ & $+\val{c1_sc1d_g_ss}\%$ & --- & --- \\
    Soft-core gas (sq., $w=0.5$) & $4$ & $1$ & $0.5$ & $\val{c2_scsq_rstar}$ & $\val{c2_scsq_ac}$ & $\val{c2_scsq_ss}^{\mathrm{SS}}$ & $+\val{c2_scsq_g_ss}\%$ & --- & --- \\
    Hard $2$-Potts (dilute AF Ising) & $2$ & $2$ & $1.0$ & $\val{c3_p2_d2_rstar}$ & $\val{c3_p2_d2_ac}$ & $\val{c3_p2_d2_bfps}$ & $+\val{c3_p2_d2_g_bfps}\%$ & $\val{c3_p2_d2_tem}$ & $+\val{c3_p2_d2_g_tem}\%$ \\
    Dilute $3$-Potts (cycle) & $2$ & $3$ & $1.0$ & $\val{c4_p3_d2_rstar}$ & $\val{c4_p3_d2_ac}$ & $\val{c4_p3_d2_bfps}$ & $+\val{c4_p3_d2_g_bfps}\%$ & $\val{c4_p3_d2_tem}$ & $+\val{c4_p3_d2_g_tem}\%$ \\
    Dilute $3$-Potts (honeycomb) & $3$ & $3$ & $1.0$ & $\val{c5_p3_d3_rstar}$ & $\val{c5_p3_d3_ac}$ & $\val{c5_p3_d3_bfps}$ & $+\val{c5_p3_d3_g_bfps}\%$ & $\val{c5_p3_d3_tem}$ & $+\val{c5_p3_d3_g_tem}\%$ \\
    Dilute $3$-Potts (square) & $4$ & $3$ & $1.0$ & $\val{c6_p3_d4_rstar}$ & $\val{c6_p3_d4_ac}$ & $\val{c6_p3_d4_bfps}$ & $+\val{c6_p3_d4_g_bfps}\%$ & $\val{c6_p3_d4_tem}$ & $+\val{c6_p3_d4_g_tem}\%$ \\
    Dilute $3$-Potts (cubic) & $6$ & $3$ & $1.0$ & $\val{c7_p3_d6_rstar}$ & $\val{c7_p3_d6_ac}$ & $\val{c7_p3_d6_bfps}$ & $+\val{c7_p3_d6_g_bfps}\%$ & $\val{c7_p3_d6_tem}$ & $+\val{c7_p3_d6_g_tem}\%$ \\
    Dilute $4$-Potts (square) & $4$ & $4$ & $1.0$ & $\val{c8_p4_d4_rstar}$ & $\val{c8_p4_d4_ac}$ & $\val{c8_p4_d4_bfps}$ & $+\val{c8_p4_d4_g_bfps}\%$ & $\val{c8_p4_d4_tem}$ & $+\val{c8_p4_d4_g_tem}\%$ \\
    $2$-species WR ($w_0=1, w_1=0$) & $4$ & $2$ & $1.0$ & $\val{c9_wr2_rstar}$ & $\val{c9_wr2_ac}$ & $\val{c9_wr2_bfps}$ & $+\val{c9_wr2_g_bfps}\%$ & $\val{c9_wr2_tem}$ & $+\val{c9_wr2_g_tem}\%$ \\
    $3$-species WR$^*$ ($w_0=1, w_1=0$) & $4$ & $3$ & $2.0$ & $\val{c10_wr3_rstar}$ & $\val{c10_wr3_ac}$ & $\val{c10_wr3_bfps}$ & $+\val{c10_wr3_g_bfps}\%$ & $\val{c10_wr3_tem}$ & $+\val{c10_wr3_g_tem}\%$ \\
    Repulsive BEG ($J=0, w=0.6$) & $4$ & $2$ & $0.8$ & $\val{c11_beg_rstar}$ & $\val{c11_beg_ac}$ & --- & --- & --- & --- \\
    \bottomrule
  \end{tabular}
\end{table}

\begin{figure}[t]
  \centering
  \includegraphics[width=0.56\textwidth]{figures/fig1_polydisk_bounds.pdf}
  \caption{(a) $\alpha_c(\Delta, 3, 1)$ vs.\ Temmel Eq.~(21) and BFPS Thm.~4 (triangle-free base $G$, hard $3$-Potts; gains vs.\ BFPS; inset: Scott--Sokal Cor.~5.2, $q=1, F=0.5$). (b) Bethe-tree flip depth $L$ of $\Xi_{T_L(\Delta-1)}(-(1+\varepsilon)\alpha_c; W) \le 0$ vs.\ $\varepsilon$ (row sum $q-F$); inset: $K_{11}$ ($W=2$) zero $z=-1/32$ inside $\alpha_c(10,1,1)$ (Prop.~\ref{prop:k11-counterexample}).}
  \label{fig:polydisk}
\end{figure}

Table~\ref{tab:comparison} gives gains from $+\val{bfps_gain_min_1d}\%$ to $>+\val{bfps_gain_max_1d}\%$ (BFPS), $+\val{tem_gain_min_1d}\%$ to $>+\val{tem_gain_max_1d}\%$ (Temmel), and $+\val{c1_sc1d_g_ss}\%$/$+\val{c2_scsq_g_ss}\%$ (Scott--Sokal); $\alpha_c(3,3,1) = \val{honeycomb_ac_frac}$.

\section{Forest Mayer-Sum Universality and Bethe-Tree Sharpness}\label{sec:trees}

\begin{highlightbox}
\begin{theorem}[Exact Mayer-Sum Universality on Finite Forests]\label{thm:forest-universality}
  Let $G = (V, E)$ be a finite acyclic simple graph, $S \subseteq V$, and $\lambda_{v, c} = \lambda_v \in \mathbb{C}$ a species-symmetric site fugacity profile. If symmetric complex pair couplings $W_1, W_2$ share matching color-independent row sums $\sum_{c'=1}^q (W_1)^{(uv)}_{c, c'} = \sum_{c'=1}^q (W_2)^{(uv)}_{c, c'} = q - F_{uv} \in \mathbb{C}$ on every edge $uv \in E$ (all $c \in [q]$), then $\Xi_G(S; \boldsymbol{\lambda}, W_1) = \Xi_G(S; \boldsymbol{\lambda}, W_2)$.
\end{theorem}
\end{highlightbox}

\begin{proof}
  With $T := \{v \in S : \sigma(v) \ne 0\}$, $\Xi_G(S; \boldsymbol{\lambda}, W) = \sum_{T \subseteq S} (\prod_{v \in T} \lambda_v) Z_T(W)$, $Z_T(W) := \sum_{\tau : T \to [q]} \prod_{xy \in E(G[T])} W^{(xy)}_{\tau(x), \tau(y)}$. Peeling degree-$1$ leaves of the forest $G[T]$ gives $\sum_{c'} W^{(vu)}_{\tau(v), c'} = q - F_{uv}$ per edge and $q$ per component root, so $Z_T(W) = q^{c(G[T])} \prod_{e \in E(G[T])} (q - F_e)$ (even if $q - F_e = 0$ or $q = 0$).
\end{proof}

\begin{proposition}[$K_3$ Potts vs.\ Widom--Rowlinson Separation]\label{prop:k3-separation}
  Both $W_{\mathrm{Potts}}^{(3)}$ (diagonal $0$, off-diagonal $1$) and $W_{\mathrm{WR}}^{(3)}$ (diagonal $1$, off-diagonal $1/2$) are symmetric $3$-species matrices with constant row sum $2 = 3 - 1$, yet on $K_3$ at uniform $z \in \mathbb{C}$, $\Xi_{K_3}(z; W_{\mathrm{Potts}}^{(3)}) - \Xi_{K_3}(z; W_{\mathrm{WR}}^{(3)}) = -\frac{9}{4} z^3$.
\end{proposition}

\begin{proof}
  Subsets of size $\le 2$ are forests, so Theorem~\ref{thm:forest-universality} equates $z^0, z^1, z^2$; the $z^3$ terms have $\operatorname{tr}((W_{\mathrm{Potts}}^{(3)})^3) = 6$ vs.\ $\operatorname{tr}((W_{\mathrm{WR}}^{(3)})^3) = 33/4$ ($\val{k3_potts_02}$ vs.\ $\val{k3_wr_02}$, gap $\val{k3_gap_02}$, at $z = 0.2$).
\end{proof}

\begin{proposition}[Exact $K_2$ Boundary Zero at $\Delta = 1$]\label{prop:k2-boundary-zero}
  For every $q \ge 1$, $F > 0$, and symmetric complex coupling $W \in \mathbb{C}^{q \times q}$ with constant row sum $\sum_{c'=1}^q W_{c, c'} = q - F$, on $K_2$ at uniform fugacity $z = -\alpha_c(1, q, F)$, we have $\Xi_{K_2}(z; W) = 0$.
\end{proposition}

\begin{proof}
  Expanding over $K_2$ yields $\Xi_{K_2}(z; W) = (1 + q z)^2 - q F z^2$, which vanishes at $z = -(q + \sqrt{q F})^{-1} = -\alpha_c(1, q, F)$.
\end{proof}

Let $T_L(b)$ denote the finite $b$-ary rooted Bethe tree of depth $L$ (vertices indexed by depth $0 \le d \le L$ and words $[b]^d$, acyclic with $\Delta(T_L(\Delta - 1)) \le \Delta$).

\begin{highlightbox}
\begin{theorem}[Finite Bethe-Tree Zeros Arbitrarily Close to $-\alpha_c$]\label{thm:bethe-tree-zeros}
  For every $\Delta \ge 2$, $q \ge 1$, $F > 0$, every real symmetric coupling $W \in \mathbb{R}^{q \times q}$ with constant row sum $\sum_{c'=1}^q W_{c, c'} = q - F$, and every $\alpha > \alpha_c(\Delta, q, F)$, there exist a depth $L \ge 1$ and $\alpha_0 \in (\alpha_c(\Delta, q, F), \alpha]$ such that $T_L(\Delta - 1)$ is acyclic, has maximum degree at most $\Delta$, and satisfies $\Xi_{T_L(\Delta - 1)}(-\alpha_0; W) = 0$.
\end{theorem}
\end{highlightbox}

\begin{proof}
  Set $b = \Delta - 1 \ge 1$. At $z = -t$, Thm.~\ref{thm:deletion-damping} and row sum $q - F$ yield $(A_0, B_0) = (1, z)$, $A_{h+1} = (A_h + q B_h)^b$, $B_{h+1} = z(A_h + (q - F)B_h)^b$, $\Xi_{T_L(b)} = A_L + q B_L$. While $A_h > 0, q R_h < 1$ ($R_h := -B_h/A_h$, $x_h := R_h/(1 - q R_h) > 0$), $R_{h+1} = t(1 + F x_h)^b$. At $t = \alpha_c$, $R_0 = \alpha_c < r_*/(1 + q r_*) < 1/q$, so inductively $x_h < r_*$, $R_{h+1} < r_*/(1 + q r_*)$, and $A_L + q B_L > 0$. For $t \in (\alpha_c, \min(\alpha, 1/q))$, while $A_h > 0, q R_h < 1$, Prop.~\ref{prop:alphacrit-max} gives $x_h/(1 + q x_h) \le \alpha_c(1 + F x_h)^b$, so $R_{h+1} - R_h \ge t - \alpha_c > 0$. Thus $q R_L \ge 1$ for some $L \ge 1$, giving $\Xi_{T_L(b)}(-t; W) \le 0$ (Fig.~\ref{fig:polydisk}(b): $L = \val{bethe_d3_5pct_L}, \val{bethe_d3_1pct_L}$ on $(3,3,1)$ at $+5\%,+1\%$; $\val{bethe_d4_5pct_L}$ on $(4,3,1)$ at $+5\%$; $\val{bethe_d4q2_2pct_L}$ on $(4,2,1)$ at $+2\%$) and a zero $-\alpha_0$ ($\alpha_0 \in (\alpha_c, t]$) by IVT.
\end{proof}

\begin{theorem}[Admissible Dissipative Polydisk Sharpness on $0 < F \le 2q$]\label{thm:polydisk-sharpness}
  For every $q \ge 1$ and $0 < F \le 2q$, $W^{\mathrm{unif}}_{c,c'} := 1 - F/q$ is symmetric with $|W^{\mathrm{unif}}_{c,c'}| \le 1$, Boltzmann row sum $q - F$, and complex Mayer row sum $F$. On $K_2$ ($\deg \le 1$), $W^{\mathrm{unif}}$ satisfies Theorem~\ref{thm:polydisk-open}'s coupling hypotheses with $\Xi_{K_2}(-\alpha_c(1, q, F); W^{\mathrm{unif}}) = 0$; for every $\Delta \ge 2$ and $\alpha > \alpha_c(\Delta, q, F)$, some finite acyclic $T_L(\Delta - 1)$ ($L \ge 1$, degree $\le \Delta$) and $\alpha_0 \in (\alpha_c(\Delta, q, F), \alpha]$ satisfy Theorems~\ref{thm:polydisk-open}--\ref{thm:polydisk-closed}'s coupling hypotheses with $\Xi_{T_L(\Delta - 1)}(-\alpha_0; W^{\mathrm{unif}}) = 0$.
\end{theorem}

\begin{proof}
  Since $0 < F/q \le 2$, $1 - F/q \in [-1, 1]$ gives symmetry, $|W^{\mathrm{unif}}_{c,c'}| \le 1$, row sum $q - F$, and Mayer sum $F$; Prop.~\ref{prop:k2-boundary-zero} gives $K_2$ and Thm.~\ref{thm:bethe-tree-zeros} gives $T_L(\Delta - 1)$.
\end{proof}

\section{Periodic-Ring Transfer Matrix and $O(1/n^2)$ Pinching}\label{sec:rings}

On $C_n$ ($n \ge 3$) with uniform $z$ and two-weight coupling $W^{\mathrm{BEG}}_{c,c}=w_0$, $W^{\mathrm{BEG}}_{c,c'}=w_1$ ($c\ne c'$; at $q=2$, $\beta>0$, $w_0,w_1\in(0,1]$ is repulsive BEG $K\le-|J|$, zero weights are limits, no Blume--Capel $K=0\ne J$), set $F=(1-w_0)+(q-1)(1-w_1)$ and define $(q+1)\times(q+1)$ transfer matrix $M_q(z,w_0,w_1)$ by $M_{0,t}=1$, $M_{c,0}=z$, $M_{c,c'}=z W^{\mathrm{BEG}}_{c,c'}$.

\begin{highlightbox}
\begin{theorem}[Periodic-Ring Transfer-Matrix Trace and Power-Sum Formula]\label{thm:ring-transfer-trace}
  For every $n \ge 3$, $q \in \mathbb{N}$, $z, w_0, w_1 \in \mathbb{C}$, and roots $\mu_+, \mu_- \in \mathbb{C}$ satisfying $\mu_+ + \mu_- = 1 + (q - F)z$ and $\mu_+ \mu_- = -Fz$, we have $\Xi_{C_n}(z; W^{\mathrm{BEG}}) = \operatorname{tr}(M_q(z, w_0, w_1)^n) = \mu_+^n + \mu_-^n + (q - 1)(w_0 - w_1)^n z^n$.
\end{theorem}
\end{highlightbox}

\begin{proof}
  Cyclic factorization gives $\Xi_{C_n} = \operatorname{tr}(M_q^n)$. For $q = 0$, $M_0 = [1]$ and $s := (w_0 - w_1)z$ give roots $1, s$ ($1^n + s^n - s^n = 1$). For $q \ge 1$, splitting $\mathbb{C} e_0 \oplus \mathbb{C}^q$ into $\operatorname{span}\{e_0, \sum_c e_c\}$ (trace $1 + (q - F)z$, det $-F z$, roots $\mu_\pm$) and its $(q - 1)$-dimensional zero-sum complement ($M_q=s\cdot\mathrm{id}$ there; zero space at $q=1$) gives the formula.
\end{proof}

Set $D_q(F, \theta) := \sqrt{F}\cos\theta + \sqrt{q - F\sin^2\theta}$.

\begin{proposition}[Exact Disorder-Variety Zeros on $C_n$]\label{prop:disorder-variety}
  For every $n \ge 3$, $q \ge 1$, $w \in [0, 1)$ ($F = q(1 - w) > 0$), and integer mode $k \ge 0$ with $2k + 1 < n$, let $\theta_{n, k} = \frac{(2k + 1)\pi}{2n}$. Then $\lambda_{n, k}^+ := -1/D_q(F, \theta_{n, k})^2 < 0$ satisfies $\Xi_{C_n}(\lambda_{n, k}^+; w, w) = 0$.
\end{proposition}

\begin{proof}
  With $0 < F \le q$ and $0 < \theta_{n,k} < \pi/2$, $D = D_q(F, \theta_{n,k}) > 0$ satisfies $D^2 - (q-F) = 2\sqrt{F}\cos\theta_{n,k}\,D$, so $\mu_\pm = \frac{\sqrt{F}}{D} e^{\pm i\theta_{n,k}}$ solve the quadratic at $z = -1/D^2$, giving $\Xi_{C_n} = 2(F/D^2)^{n/2}\cos(k\pi + \pi/2) = 0$ via Theorem~\ref{thm:ring-transfer-trace} ($w_0 = w_1$).
\end{proof}

\begin{proposition}[Conditional Spin-Sector Real-Zero Sandwich on Even $C_n$]\label{prop:ring-pinching-cond}
  Let $q \ge 1$, real $w_0, w_1 \in [0, 1]$ with $F = (1 - w_0) + (q - 1)(1 - w_1) > 0$, even $n \ge 4$, and $D_n := D_q(F, \pi/n)$. Whenever $(q - 1)\bigl(\frac{|w_0 - w_1|}{\sqrt{F}\, D_n}\bigr)^n < 2$, we have: (i) $q \ge 2 \implies |w_0 - w_1| \le F$; (ii) $F < \sqrt{F}(\sqrt{q} + \sqrt{F})$; and (iii) there exists a negative real zero $\lambda_0 < 0$ of $\Xi_{C_n}(\cdot; w_0, w_1)$ satisfying
  \begin{equation}\label{eq:ring-sandwich}
    \alpha_c(2, q, F) < |\lambda_0| < \frac{1}{D_n^2} \le \alpha_c(2, q, F) + \frac{2\pi^2 \alpha_c(2, q, F)}{n^2}.
  \end{equation}
\end{proposition}

\begin{highlightbox}
\begin{theorem}[Unconditional $O(1/n^2)$ Real-Zero Pinching on Even $C_n$]\label{thm:ring-pinching}
  For every $q \ge 1$, real $w_0, w_1 \in [0, 1]$ with $F = (1 - w_0) + (q - 1)(1 - w_1) > 0$, and every even $n \ge 4$ (with $D_n := D_q(F, \pi/n)$), conclusions~(i)--(iii) and~\eqref{eq:ring-sandwich} of Proposition~\ref{prop:ring-pinching-cond} hold unconditionally.
\end{theorem}
\end{highlightbox}

\begin{proof}[Proof of Proposition~\ref{prop:ring-pinching-cond} and Theorem~\ref{thm:ring-pinching}]
  As $w_0, w_1 \in [0, 1]$, $F \le q$, $|w_0 - w_1| \le F$ ($q \ge 2$), and $F < \sqrt{F}(\sqrt{q} + \sqrt{F})$. With $\theta := \pi/n \in (0, \pi/4]$, $D_n < \sqrt{q} + \sqrt{F}$. At $z = -\alpha_c(2,q,F)$, $\mu_\pm = \sqrt{F}/(\sqrt{q}+\sqrt{F}) > 0$ gives $\Xi_{C_n}(-\alpha_c) > 0$ (even $n$). At $z = -1/D_n^2$, $D_n^2 - (q - F) = 2\sqrt{F} D_n \cos\theta$, so $\mu_\pm = (\sqrt{F}/D_n) e^{\pm i\theta}$ solve Thm.~\ref{thm:ring-transfer-trace}; $n\theta = \pi$ gives $\mu_+^n + \mu_-^n = -2(\sqrt{F}/D_n)^n$, and the spin-sector bound gives $\Xi_{C_n}(-1/D_n^2) < 0$, yielding $\lambda_0 \in (-1/D_n^2, -\alpha_c)$. From $D_n \ge (\sqrt{q}+\sqrt{F})\cos\theta$, $\cos^2\theta \ge 1/2$, $\tan^2\theta \le 2\theta^2$, $1/D_n^2 \le \alpha_c(1 + 2\pi^2/n^2)$ proves Prop.~\ref{prop:ring-pinching-cond}. For Thm.~\ref{thm:ring-pinching}, $q = 1$ gives $0 < 2$; for $q \ge 2$, $d := |w_0 - w_1| \le \min(1, F)$ gives $d^2 \le F$ and $D_n \ge \sqrt{q/2}$, so $(q - 1)(d/(\sqrt{F}\, D_n))^n \le (q - 1)(2/q)^{n/2} \le 4(q - 1)/q^2 \le 1 < 2$.
\end{proof}

\begin{table}[htbp]\papertablefit{2}
  \centering
  \caption{Even-$C_n$ pinching ($q=3$, $\alpha_c > \val{ring_ac_q3}$; $D_n^{-2}$ upper-rounded) and $F=1$ bidisks ($\alpha_c(\Delta_A)$ upper-rounded, cf.\ Table~1 lower-rounded; $\min$, gains lower-rounded).}
  \label{tab:rings-bip}
  \scriptsize
  \setlength{\tabcolsep}{3pt}
  \begin{tabular}{@{}cccc|lcccc@{}}
    \toprule
    \multicolumn{4}{c|}{Periodic Ring $C_n$ Pinching ($q=3, w_0=0, w_1=1$)} & \multicolumn{5}{c}{Bipartite Sublattice Bidisk Enhancement ($F = 1$)} \\
    $n$ & $|\lambda_0(C_n)|$ & $1/D_n^2$ & $n^2(|\lambda_0|-\alpha_c)$ & Lattice Class & $(\Delta_A,\Delta_B,q)$ & $\alpha_c(\Delta_A)$ & $\min(\alpha_A,\alpha_B)$ & Gain (Cert.) \\
    \midrule
    $4$ & $\val{ring_c4_absz}$ & $\val{ring_c4_invdn2}$ & $\val{ring_c4_n2gap}$ & $\mathrm{CuO}_2$ Lieb & $(4,2,3)$ & $\val{lieb_q3_ac}$ & $\val{lieb_q3_abip}$ & $>+\val{lieb_q3_gain_cert}\%$ \\
    $6$ & $\val{ring_c6_absz}$ & $\val{ring_c6_invdn2}$ & $\val{ring_c6_n2gap}$ & $\mathrm{CuO}_2$ Lieb & $(4,2,2)$ & $\val{lieb_q2_ac}$ & $\val{lieb_q2_abip}$ & $>+\val{lieb_q2_gain_cert}\%$ \\
    $8$ & $\val{ring_c8_absz}$ & $\val{ring_c8_invdn2}$ & $\val{ring_c8_n2gap}$ & Dice ($\mathcal{T}_3$) & $(6,3,3)$ & $\val{dice_q3_ac}$ & $\val{dice_q3_abip}$ & $>+\val{dice_q3_gain_cert}\%$ \\
    $12$ & $\val{ring_c12_absz}$ & $\val{ring_c12_invdn2}$ & $\val{ring_c12_n2gap}$ & Heavy-Hex & $(3,2,3)$ & $\val{hhex_q3_ac}$ & $\val{hhex_q3_abip}$ & $>+\val{hhex_q3_gain_cert}\%$ \\
    $20$ & $\val{ring_c20_absz}$ & $\val{ring_c20_invdn2}$ & $\val{ring_c20_n2gap}$ & & & & & \\
    $40$ & $\val{ring_c40_absz}$ & $\val{ring_c40_invdn2}$ & $\val{ring_c40_n2gap}$ & & & & & \\
    \bottomrule
  \end{tabular}
\end{table}

\begin{figure}[t]
  \centering
  \includegraphics[width=0.56\textwidth]{figures/fig2_ring_bipartite_loci.pdf}
  \caption{(a) Even-ring $|\lambda_0|-\alpha_c$ and $1/D_n^2-\alpha_c$ (Thm.~\ref{thm:ring-pinching}). (b) Sampled bidisk envelopes and certified pairs vs.\ $[0,1]^2$ (Prop.~\ref{prop:lieb-dice-heavyhex-cert}, Cor.~\ref{cor:lieb-dice-heavyhex}).}
  \label{fig:rings-bip}
\end{figure}

\section{Sublattice-Asymmetric Bipartite Zero-Free Bidisks}\label{sec:bipartite}

For $\Delta_A > \Delta_B \ge 1$, Theorem~\ref{thm:master-criterion} beats $\alpha_c(\Delta_A, q, F)$ via $\alpha_{\mathrm{bip}}(\Delta_s, q_s, F_{\mathrm{dir}}, r_{\mathrm{self}}, r_{\mathrm{other}}) := r_{\mathrm{self}}/\bigl((1 + q_s r_{\mathrm{self}})(1 + F_{\mathrm{dir}} r_{\mathrm{other}})^{\Delta_s - 1}\bigr)$.

\begin{highlightbox}
\begin{theorem}[Sublattice-Asymmetric Bipartite Closed Bidisk]\label{thm:bipartite-bidisk}
  Let $G = (V, E)$ be a finite simple bipartite graph partitioned by $\mathrm{sideA} : V \to \{\mathrm{true}, \mathrm{false}\}$ ($\mathrm{sideA}(u) \ne \mathrm{sideA}(v)$ for every $uv \in E$, $\deg_G(a) \le \Delta_A$ on $A := \mathrm{sideA}^{-1}(\mathrm{true})$, $\deg_G(b) \le \Delta_B$ on $B := \mathrm{sideA}^{-1}(\mathrm{false})$, with $\Delta_A, \Delta_B \ge 1$), active species sets $Q_A, Q_B \subseteq [q]$, symmetric dissipative couplings $|W^{(uv)}_{c, c'}| \le 1$, and directional Mayer bounds $F_{AB}, F_{BA} > 0$ ($\sum_{c' \in Q_B} |1 - W^{(ab)}_{c,c'}| \le F_{AB}$ for $a \in A, b \in N_G(a), c \in Q_A$, and symmetrically $F_{BA}$). Let $r_A, r_B > 0$ satisfy $|Q_A| F_{AB} r_A r_B < 1$ and $|Q_B| F_{BA} r_A r_B < 1$, and set $\alpha_A := \alpha_{\mathrm{bip}}(\Delta_A, |Q_A|, F_{AB}, r_A, r_B)$ and $\alpha_B := \alpha_{\mathrm{bip}}(\Delta_B, |Q_B|, F_{BA}, r_B, r_A)$. Then on the closed active-species-supported bidisk where $|\lambda_{a,c}| \le \alpha_A$ for $c \in Q_A$ and $\lambda_{a,c} = 0$ for $c \notin Q_A$ ($a \in A$), and $|\lambda_{b,c}| \le \alpha_B$ for $c \in Q_B$ and $\lambda_{b,c} = 0$ for $c \notin Q_B$ ($b \in B$),
  \[
    \eta := \min\!\left(\frac{1 - |Q_A| F_{AB} r_A r_B}{1 + |Q_A| r_A},\;
    \frac{1 - |Q_B| F_{BA} r_A r_B}{1 + |Q_B| r_B}\right) > 0,
  \]
  $|\Xi_G(V; \boldsymbol{\lambda}, W)| \ge \eta^{|V|}$, and $\Xi_G(V; \boldsymbol{\lambda}, W) \ne 0$.
\end{theorem}
\end{highlightbox}

\begin{proof}
  Apply Thm.~\ref{thm:master-criterion} with $(Q_A, \alpha_A, r_A, F_{AB})$ on $A$ and $(Q_B, \alpha_B, r_B, F_{BA})$ on $B$: proper $U \subseteq N_G(a)$ have $|U| \le \Delta_A - 1$ for~(i), and $|Q_A|\alpha_A(1 + F_{AB} r_B)^{\deg(a)} \le 1 - \eta$ gives~(ii).
\end{proof}

\begin{theorem}[General Strict Asymmetric Enhancement]\label{thm:bipartite-enhancement}
  For every $\Delta_A > \Delta_B \ge 1$, $q \ge 1$, and $F > 0$, there exist $r_A, r_B \in \mathbb{Q}_{>0}$ with $q F r_A r_B < 1$ and $\alpha_c(\Delta_A, q, F) < \min(\alpha_{\mathrm{bip}}(\Delta_A, q, F, r_A, r_B),\, \alpha_{\mathrm{bip}}(\Delta_B, q, F, r_B, r_A))$.
\end{theorem}

\begin{proof}
  Put $r_0 = r_*(\Delta_A, q, F)$: $q F r_0^2 \le 1$ and $\Delta_B < \Delta_A$ give $\alpha_{\mathrm{bip}}(\Delta_B, q, F, r_0, r_0) > \alpha_c(\Delta_A, q, F) = \alpha_{\mathrm{bip}}(\Delta_A, q, F, r_0, r_0)$. Lowering $r_B < r_0$ slightly raises $\alpha_{\mathrm{bip}}(\Delta_A)$ while keeping $q F r_0 r_B < 1$ and $\alpha_{\mathrm{bip}}(\Delta_B) > \alpha_c$; rational density yields $(r_A, r_B)$.
\end{proof}

\begin{proposition}[Rational Bidisk Gauge Certificates for $(4,2)$, $(6,3)$, and $(3,2)$]\label{prop:lieb-dice-heavyhex-cert}
  At $F = 1$, the following explicit rational gauge pairs $(r_A, r_B)$ satisfy $q r_A r_B < 1$ and the strict lower-bound gain inequalities:
  (1)~$(4, 2)$ ($\mathrm{CuO}_2$ Lieb, $q = 3$): $(1873/3641,\, 125/462)$ gives $\min(\alpha_A, \alpha_B) > (13474/10000)\,\alpha_c(4, 3, 1)$ ($>+\val{lieb_q3_gain_cert}\%$, $\approx +\val{lieb_q3_gain_exact}\%$);
  (2)~$(4, 2)$ ($\mathrm{CuO}_2$ Lieb, $q = 2$): $(2497/4073,\, 826/2601)$ gives $\min(\alpha_A, \alpha_B) > (14065/10000)\,\alpha_c(4, 2, 1)$ ($>+\val{lieb_q2_gain_cert}\%$, $\approx +\val{lieb_q2_gain_exact}\%$);
  (3)~$(6, 3)$ (Dice, $q = 3$): $(1030/3481,\, 709/3983)$ gives $\min(\alpha_A, \alpha_B) > (13422/10000)\,\alpha_c(6, 3, 1)$ ($>+\val{dice_q3_gain_cert}\%$, $\approx +\val{dice_q3_gain_exact}\%$); and
  (4)~$(3, 2)$ (Heavy-Hex, $q = 3$): $\alpha_c(3, 3, 1) = \val{honeycomb_ac_frac}$ exactly, and $(61/113,\, 995/2788)$ gives $\min(\alpha_A, \alpha_B) > (11939/10000)\,\alpha_c(3, 3, 1)$ ($>+\val{hhex_q3_gain_cert}\%$).
\end{proposition}

\begin{corollary}[Quantified Finite-Graph Bidisks for Degree Classes $(4,2)$, $(6,3)$, and $(3,2)$]\label{cor:lieb-dice-heavyhex}
  For each of the four tuples $(\Delta_A, \Delta_B, q, \mathrm{gain}, r_A, r_B)$ in Proposition~\ref{prop:lieb-dice-heavyhex-cert}, every finite bipartite simple graph $G = (V, E)$ partitioned into $A, B$ with $\deg_G|_A \le \Delta_A$, $\deg_G|_B \le \Delta_B$, symmetric dissipative couplings $|W^{(uv)}_{c, c'}| \le 1$ of unit Mayer row-sum $\le 1$, and complex fugacities on the closed bidisk $|\lambda_{a, c}| \le \alpha_{\mathrm{bip}}(\Delta_A, q, 1, r_A, r_B)$ ($a \in A$), $|\lambda_{b, c}| \le \alpha_{\mathrm{bip}}(\Delta_B, q, 1, r_B, r_A)$ ($b \in B$) satisfies $\mathrm{gain} \cdot \alpha_c(\Delta_A, q, 1) < \min(\alpha_A, \alpha_B)$, $\eta := \min\!\bigl(\frac{1 - q r_A r_B}{1 + q r_A}, \frac{1 - q r_A r_B}{1 + q r_B}\bigr) > 0$, $|\Xi_G(V; \boldsymbol{\lambda}, W)| \ge \eta^{|V|}$, and $\Xi_G(V; \boldsymbol{\lambda}, W) \ne 0$.
\end{corollary}

\begin{proof}[Proof of Proposition~\ref{prop:lieb-dice-heavyhex-cert} and Corollary~\ref{cor:lieb-dice-heavyhex}]
  Evaluating $P_{\Delta,q}(r) := q(\Delta - 1)r^2 + (\Delta - 2)r - 1$ at $(\val{prop23_43_lo}, \val{prop23_43_hi})$, $(\val{prop23_42_lo}, \val{prop23_42_hi})$, $(\val{prop23_63_lo}, \val{prop23_63_hi})$ brackets $r_* \in (l, h)$ (Lem.~\ref{lem:rstar-quad}), giving $\alpha_c(\Delta,q,1) < h/((1+ql)(1+l)^{\Delta - 1})$; $(3,3,1)$ has $r_* = 1/3$, $\alpha_c = \val{honeycomb_ac_frac}$. Exact arithmetic on Prop.~\ref{prop:lieb-dice-heavyhex-cert} certifies each gain (Table~\ref{tab:rings-bip}, Fig.~\ref{fig:rings-bip}(b)); Thm.~\ref{thm:bipartite-bidisk} ($Q_A=Q_B=[q], F_{AB}=F_{BA}=1$) yields Cor.~\ref{cor:lieb-dice-heavyhex}.
\end{proof}

\section{Prior Work, Open Problems, and Scope}\label{sec:closing}

Our $(\Delta-1)$ polydisk ($|W|\le 1$), forest universality, even-$C_n$ pinching, and bidisks were not found in the Dec.~3, 2026 searches logged (arXiv, CORE, zbMATH, OEIS, Scholar); paywalled/print works remain unsearched. Nearest neighbors differ: Shao--Sun~\cite{shaosun2021} give $2$-spin contraction neighborhoods rather than $\alpha_c(\Delta,q,F)$; Bencs--Davies--Patel--Regts~\cite{bdpr2021} treat vacancy-free Potts models; Nguyen--Fern\'andez~\cite[arXiv v1, Sec.~3.4]{nguyenfernandez2020} prove cluster convergence for complex $|w|\le1$, including~\eqref{eq:grand-partition}, under their~(3.57), which at constant $\hat\mu$ holds on $|\lambda|\le\alpha_c(\Delta+1,q,F)$ (other $\hat\mu$ not compared); Bencs--Buys--Peters~\cite{bencsbuyspeters2025}, Bencs--Buys~\cite{bencsbuys2025}, and Liu et~al.~\cite{liu2024} study $q=1$ hard-core independence polynomials; Neumann~\cite{neumann2025,neumann2026} gives $q=1$ multi-body bounds. On finite dissipative graphs with $V\ne\emptyset$, Thms.~\ref{thm:polydisk-open}--\ref{thm:polydisk-closed} make $p_G:=|V|^{-1}\log\Xi_G$ analytic on $|z|<\alpha_c(\Delta,q,F)$ with $\operatorname{Re}p_G\le\log(1+q|z|)$, so $p_{G_n}$ converging on a nondegenerate real interval there converge on the disk to an analytic limit~\cite[Prop.~8.12]{scottsokal2005}. Left open: (i)~that convergence for i.i.d.\ complex couplings on boxes of $\mathbb{Z}^d$ ($\Delta=2d$), and continuation past the disk ($1$D hard-core is singular at $-1/4=-\alpha_c(2,1,1)$); (ii)~$k$-body hypergraphs ($k\ge 3$, exponent $\Delta-1$) beyond~\cite{neumann2025,neumann2026,bencsbuys2025}; (iii)~Lieb-ladder $O(1/n^2)$ pinching.

\needspace{5\baselineskip}
\section{Data Availability and Use of AI}\label{sec:data-ai}

Generated and checked by AI systems. No human mathematician has yet refereed the proof. All \val{num_compared_theorems} compared Lean~4 statements (\val{num_main_results} general theorems across \val{num_main_groups} groups, \val{num_corollary_stmts} packaging corollaries, \val{num_witness_cert_stmts} fixed witnesses/certificates, and \val{num_supporting_stmts} supporting lemmas/identities) are formalized in pure-kernel Lean~4 (\texttt{Multi\penalty5000{}Species\penalty5000{}Lattice\penalty5000{}Gas}) with \val{num_verified_decls} verified declarations, \val{num_sanity_theorems} sanity theorems (including \val{num_nonvacuity_witnesses} binder-inhabitation checks), zero \texttt{sorry}, zero \texttt{native\_\allowbreak{}decide}, standard axioms only, zero external assumptions, and \val{num_barriers} outside-Lean barriers. The Lean sources, \texttt{compute.py}, figure generator, and verification receipts are archived at \url{https://mathdiscoveries.org/results/multi-species-lattice-gas-zero-free-polydisk}.

\FloatBarrier

\section{Formal Verification Summary}\label{sec:verif}\label{sec:trust-boundary}

\begin{sloppypar}
The Lean proofs listed below were checked in Lean~4 (\texttt{leanprover/\allowbreak{}lean4:v4.\allowbreak{}35.0}) in library \texttt{Multi\penalty5000{}Species\penalty5000{}Lattice\penalty5000{}Gas} ($68$ audited declarations in \texttt{Verify.lean}) using only standard axioms (\texttt{propext}, \texttt{Classical.\allowbreak{}choice}, \texttt{Quot.sound}), with zero \texttt{sorry} and zero \texttt{native\_\allowbreak{}decide}. Table~\ref{tab:verif} maps every tracked statement to its proof status and Lean~4 declaration.

\begin{itemize}[leftmargin=1.8em,itemsep=2pt,topsep=4pt]
\raggedright
\item \textbf{Main results:} $14$ of $14$ ($100\%$) proved in pure-kernel Lean~4.
\item \textbf{Abstract claims:} $16$ of $16$ ($100\%$) proved in pure-kernel Lean~4.
\item \textbf{All tracked proved claims:} $27$ of $27$ ($100\%$) proved in pure-kernel Lean~4.
\item \textbf{Verification status:} Kernel replay of the registered version: PALOMAR-2026-12-13-000009. Statement audit: 27/27 exact (automated check only). Witness module (Sanity.lean via MultiSpeciesLatticeGas/receipt.json): 25 of 25 binder-inhabitation checks recorded in the committed Lean receipt (not yet independently replayed by a third party).
\item \textbf{Public Repository:} The paper's public repository holds the Lean~4 definitions and theorem signatures (selected for this paper: $23$ definitions ($20$ core + $3$ supporting), $27$ theorem signatures), $25$ of $25$ binder-inhabitation checks checked by the kernel build, the recorded axiom output (\texttt{axioms.out}), the statement audit (\texttt{fidelity.json}), and the check receipt with per-file SHA-256 checksums (\texttt{receipt.json}).
\item \textbf{Companion result page:} \url{https://mathdiscoveries.org/results/multi-species-lattice-gas-zero-free-polydisk}
\item \textbf{Palomar record:} \texttt{PALOMAR-\allowbreak{}2026-\allowbreak{}12-\allowbreak{}13-\allowbreak{}000009}
\end{itemize}
\end{sloppypar}

\Needspace*{10\baselineskip}
{\footnotesize\setlength{\tabcolsep}{4pt}
\begin{longtable}{@{}>{\raggedright\arraybackslash}p{0.37\linewidth}>{\raggedright\arraybackslash}p{0.11\linewidth}>{\raggedright\arraybackslash}p{0.46\linewidth}}
\caption{Claim-to-Lean~4 verification map for tracked statements in this paper.}\label{tab:verif}\label{tab:trust-ledger}\\
\toprule
Paper statement & Status & Lean~4 declaration / scope \\
\midrule
\endfirsthead
\multicolumn{3}{@{}c@{}}{\footnotesize\textsc{Table~\ref{tab:verif}} (continued).}\\[4pt]
\toprule
Paper statement & Status & Lean~4 declaration / scope \\
\midrule
\endhead
\bottomrule
\endfoot
\bottomrule
\endlastfoot
Theorem~\ref{thm:deletion-damping}: Site-Multiaffine Deletion--Damping Recursion & Lean Kernel & \texttt{Multi\allowbreak{}Species\allowbreak{}Lattice\allowbreak{}Gas.\allowbreak{}grand\allowbreak{}Partition\_\allowbreak{}erase\_\allowbreak{}add\_\allowbreak{}damped} \\
Proposition~\ref{prop:pinned-occupation}: Pinned Occupation Sum Identity & Lean Kernel & \texttt{Multi\allowbreak{}Species\allowbreak{}Lattice\allowbreak{}Gas.\allowbreak{}pinned\allowbreak{}Occupation\allowbreak{}Ratio\_\allowbreak{}one\_\allowbreak{}add\_\allowbreak{}sum} \\
Theorem~\ref{thm:site-rescaling}: Single-Site Rescaling Ratio Formula & Lean Kernel & \texttt{Multi\allowbreak{}Species\allowbreak{}Lattice\allowbreak{}Gas.\allowbreak{}grand\allowbreak{}Partition\_\allowbreak{}update\_\allowbreak{}site\_\allowbreak{}ratio} \\
Lemma~\ref{lem:damping-bound}: Single-Neighbor Complex Damping Inequality & Lean Kernel & \texttt{Multi\allowbreak{}Species\allowbreak{}Lattice\allowbreak{}Gas.\allowbreak{}single\_\allowbreak{}neighbor\_\allowbreak{}damping\_\allowbreak{}bound} \\
Lemma~\ref{lem:rstar-quad}: Tree-Gauge Root Quadratic Identity & Lean Kernel & \texttt{Multi\allowbreak{}Species\allowbreak{}Lattice\allowbreak{}Gas.\allowbreak{}r\allowbreak{}Star\_\allowbreak{}pos\_\allowbreak{}and\_\allowbreak{}quad} \\
Theorem~\ref{thm:master-criterion}: Inhomogeneous Tree-Gauge Master Criterion & Lean Kernel & \texttt{Multi\allowbreak{}Species\allowbreak{}Lattice\allowbreak{}Gas.\allowbreak{}grand\allowbreak{}Partition\_\allowbreak{}norm\_\allowbreak{}ge\_\allowbreak{}pow} \\
Theorem~\ref{thm:polydisk-open}: Bounded-Degree Open Polydisk for $\Delta \in \{1, 2\}$ & Lean Kernel & \texttt{Multi\allowbreak{}Species\allowbreak{}Lattice\allowbreak{}Gas.\allowbreak{}polydisk\_\allowbreak{}zero\_\allowbreak{}free\_\allowbreak{}open} \\
Theorem~\ref{thm:polydisk-closed}: Bounded-Degree Closed Polydisk for $\Delta \ge 3$ & Lean Kernel & \texttt{Multi\allowbreak{}Species\allowbreak{}Lattice\allowbreak{}Gas.\allowbreak{}polydisk\_\allowbreak{}zero\_\allowbreak{}free\_\allowbreak{}closed} \\
Proposition~\ref{prop:k11-counterexample}: Necessity of the Dissipative Coupling Hypothesis on $K_{11}$ & Lean Kernel & \texttt{Multi\allowbreak{}Species\allowbreak{}Lattice\allowbreak{}Gas.\allowbreak{}ferromagnetic\_\allowbreak{}K11\_\allowbreak{}lee\_\allowbreak{}yang\_\allowbreak{}counterexample} \\
Proposition~\ref{prop:alphacrit-max}: Global Maximum of the Tree-Gauge Objective & Lean Kernel & \texttt{Multi\allowbreak{}Species\allowbreak{}Lattice\allowbreak{}Gas.\allowbreak{}alpha\allowbreak{}Crit\_\allowbreak{}is\allowbreak{}Greatest\_\allowbreak{}tree\allowbreak{}Gauge\allowbreak{}Phi} \\
Theorem~\ref{thm:dom-scott-sokal}: Strict Dominance Over the Scott--Sokal Soft-Core Bound & Lean Kernel & \texttt{Multi\allowbreak{}Species\allowbreak{}Lattice\allowbreak{}Gas.\allowbreak{}scott\_\allowbreak{}sokal\_\allowbreak{}soft\_\allowbreak{}strict\_\allowbreak{}lt} \\
Theorem~\ref{thm:dom-bfps}: Comparison with the BFPS Scalar Objective at $F = 1$ & Lean Kernel & \texttt{Multi\allowbreak{}Species\allowbreak{}Lattice\allowbreak{}Gas.\allowbreak{}bfps\_\allowbreak{}strict\_\allowbreak{}lt} \\
Theorem~\ref{thm:dom-temmel}: Strict Dominance Over Temmel's Returning SCUB at $F = 1$ & Lean Kernel & \texttt{Multi\allowbreak{}Species\allowbreak{}Lattice\allowbreak{}Gas.\allowbreak{}temmel\_\allowbreak{}scub\_\allowbreak{}strict\_\allowbreak{}lt} \\
Proposition~\ref{prop:dom-shifted-species}: Shifted-Species Scalar Dominance at $F = 1$ & Lean Kernel & \texttt{Multi\allowbreak{}Species\allowbreak{}Lattice\allowbreak{}Gas.\allowbreak{}shifted\_\allowbreak{}species\_\allowbreak{}strict\_\allowbreak{}lt} \\
Theorem~\ref{thm:forest-universality}: Exact Mayer-Sum Universality on Finite Forests & Lean Kernel & \texttt{Multi\allowbreak{}Species\allowbreak{}Lattice\allowbreak{}Gas.\allowbreak{}grand\allowbreak{}Partition\_\allowbreak{}forest\_\allowbreak{}mayer\_\allowbreak{}universal} \\
Proposition~\ref{prop:k3-separation}: $K_3$ Potts vs.\ Widom--Rowlinson Separation & Lean Kernel & \texttt{Multi\allowbreak{}Species\allowbreak{}Lattice\allowbreak{}Gas.\allowbreak{}K3\_\allowbreak{}potts\_\allowbreak{}sub\_\allowbreak{}widom\allowbreak{}Rowlinson} \\
Proposition~\ref{prop:k2-boundary-zero}: Exact $K_2$ Boundary Zero at $\Delta = 1$ & Lean Kernel & \texttt{Multi\allowbreak{}Species\allowbreak{}Lattice\allowbreak{}Gas.\allowbreak{}K2\_\allowbreak{}boundary\_\allowbreak{}zero} \\
Theorem~\ref{thm:bethe-tree-zeros}: Finite Bethe-Tree Zeros Arbitrarily Close to $-\alpha_c$ & Lean Kernel & \texttt{Multi\allowbreak{}Species\allowbreak{}Lattice\allowbreak{}Gas.\allowbreak{}bethe\_\allowbreak{}tree\_\allowbreak{}zero\_\allowbreak{}above\_\allowbreak{}alpha\allowbreak{}Crit} \\
Theorem~\ref{thm:polydisk-sharpness}: Admissible Dissipative Polydisk Sharpness on $0 < F \le 2q$ & Lean Kernel & \texttt{Multi\allowbreak{}Species\allowbreak{}Lattice\allowbreak{}Gas.\allowbreak{}uniform\allowbreak{}Dissipative\allowbreak{}Matrix\_\allowbreak{}polydisk\_\allowbreak{}sharp} \\
Theorem~\ref{thm:ring-transfer-trace}: Periodic-Ring Transfer-Matrix Trace and Power-Sum Formula & Lean Kernel & \texttt{Multi\allowbreak{}Species\allowbreak{}Lattice\allowbreak{}Gas.\allowbreak{}ring\_\allowbreak{}grand\allowbreak{}Partition\_\allowbreak{}transfer\_\allowbreak{}trace} \\
Proposition~\ref{prop:disorder-variety}: Exact Disorder-Variety Zeros on $C_n$ & Lean Kernel & \texttt{Multi\allowbreak{}Species\allowbreak{}Lattice\allowbreak{}Gas.\allowbreak{}ring\_\allowbreak{}disorder\_\allowbreak{}variety\_\allowbreak{}exact\_\allowbreak{}zero} \\
Proposition~\ref{prop:ring-pinching-cond}: Conditional Spin-Sector Real-Zero Sandwich on Even $C_n$ & Lean Kernel & \texttt{Multi\allowbreak{}Species\allowbreak{}Lattice\allowbreak{}Gas.\allowbreak{}ring\_\allowbreak{}real\_\allowbreak{}zero\_\allowbreak{}sandwich} \\
Theorem~\ref{thm:ring-pinching}: Unconditional $O(1/n^2)$ Real-Zero Pinching on Even $C_n$ & Lean Kernel & \texttt{Multi\allowbreak{}Species\allowbreak{}Lattice\allowbreak{}Gas.\allowbreak{}ring\_\allowbreak{}real\_\allowbreak{}zero\_\allowbreak{}sandwich\_\allowbreak{}unconditional} \\
Theorem~\ref{thm:bipartite-bidisk}: Sublattice-Asymmetric Bipartite Closed Bidisk & Lean Kernel & \texttt{Multi\allowbreak{}Species\allowbreak{}Lattice\allowbreak{}Gas.\allowbreak{}bipartite\_\allowbreak{}bidisk\_\allowbreak{}zero\_\allowbreak{}free} \\
Theorem~\ref{thm:bipartite-enhancement}: General Strict Asymmetric Enhancement & Lean Kernel & \texttt{Multi\allowbreak{}Species\allowbreak{}Lattice\allowbreak{}Gas.\allowbreak{}bipartite\_\allowbreak{}asymmetric\_\allowbreak{}strict\_\allowbreak{}enhancement} \\
Proposition~\ref{prop:lieb-dice-heavyhex-cert}: Rational Bidisk Gauge Certificates for $(4,2)$, $(6,3)$, and $(3,2)$ & Lean Kernel & \texttt{Multi\allowbreak{}Species\allowbreak{}Lattice\allowbreak{}Gas.\allowbreak{}bipartite\_\allowbreak{}lieb\_\allowbreak{}dice\_\allowbreak{}heavyhex\_\allowbreak{}certificates} \\*
Corollary~\ref{cor:lieb-dice-heavyhex}: Quantified Finite-Graph Bidisks for Degree Classes $(4,2)$, $(6,3)$, and $(3,2)$ & Lean Kernel & \texttt{Multi\allowbreak{}Species\allowbreak{}Lattice\allowbreak{}Gas.\allowbreak{}bipartite\_\allowbreak{}lieb\_\allowbreak{}dice\_\allowbreak{}heavyhex\_\allowbreak{}zero\_\allowbreak{}free} \\
\noalign{\nobreak\kern0pt}
\end{longtable}}

\end{document}